\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,longtable}
\usepackage{lmodern}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The leave lattice of deficiency-two symmetric configurations},pdfauthor={John Tripodo}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\enspace}
\title{The leave lattice of deficiency-two symmetric configurations:\\
incidence rigidity, arithmetic and automorphisms}
\author{John Tripodo\\\small Independent researcher, \href{https://orcid.org/0009-0006-9180-4953}{ORCID 0009-0006-9180-4953}}
\date{December 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
A symmetric configuration \(v_k\) consists of \(v\) points and \(v\) lines,
with \(k\) points on every line, \(k\) lines through every point, and at most
one line through any two points. We study the case \(v=k^2-k+3\), called
deficiency two. Here every point is noncollinear with exactly two others, so
the noncollinear pairs form a union of disjoint cycles, the \emph{leave}.

We prove that the leave has a rigid arithmetic structure. The set of its cycle
lengths is closed under least common multiple. Moreover, for every \(D\), the
cycles whose length divides \(D\) carry a smaller incidence of deficiency two
whenever they are a nonempty proper part of the leave. These smaller
incidences form a lattice of doubly logarithmic height, and their degrees
determine how cycles of different lengths are linked.

Combining this structure with parity and norm conditions, we show that no
symmetric configuration \(213_{15}\), \(309_{18}\), \(555_{24}\) or
\(1125_{34}\) exists. We also prove nonexistence of \(75_9\), and give a
direct Lean proof of the earlier nonexistence result for \(113_{11}\).
Further results describe the automorphisms that fix every leave cycle, show
that configurations with bounded divisor-minimal cycle lengths occur for only
\(O(X/\sqrt{\log X})\) degrees up to \(X\), characterize lifts of triplanes
to leaves made of triangles, and separate rational from nonnegative
feasibility at higher deficiency.

Thirty selected statements are covered by the Lean development from the original
incidence assumptions, including the unconditional four exclusions and portions
of the divisor lattice and parity laws. The frozen version~6 package passed
protected comparison on all thirty targets and six bundled proof kernels.
The later version~8 port preserves these statements, adds six helper proof
obligations, and passed the registry's protected mechanical verification;
editorial registration remains pending. The exact scope is recorded below.
The automorphism, general norm, density, triangle and higher-deficiency
results have written proofs only.
A computer-assisted analysis of order \(135_{12}\) is reported separately,
with its remaining archival gaps stated.
\end{abstract}

\section{Introduction}
\subsection{The question}
A \emph{symmetric configuration} \(v_k\) has \(v\) points and \(v\) lines.
Every line contains \(k\) points, every point lies on \(k\) lines, and two
distinct points lie on at most one common line. Its incidence matrix \(A\) is
a square binary matrix whose row and column sums are all \(k\) and which
contains no all-one \(2\times2\) submatrix.

Counting the points collinear with a given point shows that
\(v\ge k^2-k+1\), with equality exactly for projective planes. The difference
\(v-(k^2-k+1)\) is the \emph{deficiency}. This paper concerns deficiency two.
We assume throughout, unless stated otherwise, that \(k\ge4\) and
\[
v=k^2-k+3.
\]
Each point is then collinear with \(k(k-1)=v-3\) other points, so it is
noncollinear with exactly two. Joining noncollinear points gives a graph in
which every vertex has degree two, that is, a union of disjoint cycles. The
same holds for nonintersecting lines. These two graphs are the \emph{leaves}
of the configuration. They turn out to have the same cycle lengths.

The question is \emph{which multisets of cycle lengths can occur?} A
nonexistence proof can eliminate every multiset without ever constructing
the full incidence matrix. No symmetry of that matrix is assumed.

The argument has three stages. First, the two Gram identities force
periodic blocks, so an outside line cannot join two points of a
divisibility-selected set. Second, preserving common neighbors makes
each such set a smaller incidence, with an exact integer degree.
Third, parity and a cyclotomic norm obstruction eliminate the remaining
degree assignments. The first two stages use only integer incidence
and cycle arithmetic; number-field theory enters in the third.

\subsection{Main results}
Write \(S\) for the set of cycle lengths that occur and \(n_a\) for the number
of cycles of length \(a\) on each side.

\paragraph{The divisor lattice (Theorem~\ref{thm:ideal}).}
The set \(S\) is closed under least common multiple, so the longest length
\(L\) is the least common multiple of all lengths. Now fix \(D>0\) and select,
among both points and lines, the cycles whose length divides \(D\). If there
are any, the selected points and lines form a regular incidence of deficiency
two in their own right, of some degree \(t_D\). In numbers,
\[
 \sum_{\substack{a\in S\\a\mid D}}a n_a=t_D(t_D-1)+3,
 \qquad (t_D-1)^2\le k-3\quad\text{when the selection is proper}.
\]
We call such a selection a \emph{core}. The arithmetic of the lengths thus
forces smaller incidences to sit inside the original one, and by the last
inequality they are much smaller. A strict chain of nonempty cores has length
at most \(2+\log_2\log_2(k-1)\).

\paragraph{Links between cycles (Theorem~\ref{thm:mobius}).}
The degree of each core supplies a cumulative count of neighbors. Subtract
the contributions of intermediate divisors to recover the number of links
between two specified lengths. The resulting counts must be nonnegative
integers and satisfy occupancy constraints. The candidate profiles can
be enumerated in subexponential time (Corollary~\ref{cor:profiles}).
These are necessary tests, not a construction of incidences.

\paragraph{Parity and norms (Theorems~\ref{thm:sector}, \ref{thm:norm}
and~\ref{thm:parity-lattice}).}
Let \(m_d\) be the number of cycles whose length is divisible by \(d\). If
\(m_d\) is odd, a certain number depending only on \(k\) and \(d\) must be a
norm from the \(d\)-th cyclotomic field to its real subfield. We make this
condition explicit, and a parity theorem determines which cycle counts are
odd. Consequently, configurations whose divisor-minimal lengths are bounded
exist for at most \(O(X/\sqrt{\log X})\) degrees up to \(X\)
(Corollary~\ref{cor:bounded-min}).

\paragraph{Four exclusions (Theorem~\ref{thm:fourcases}).}
There is no symmetric configuration \(213_{15}\), \(309_{18}\), \(555_{24}\)
or \(1125_{34}\). The lattice conditions leave just 8, 7, 18 and 25 possible
profiles respectively, and an explicit prime eliminates each one. All four
orders are undecided in Tables 7.1--7.2 of the 2014 reference tables
\cite{davydov}.

\paragraph{Application to cage bounds.}
As a written consequence of Theorem~\ref{thm:fourcases} and classical
small-excess and incidence obstructions, the minimum orders of
\((15,6)\)- and \((34,6)\)-cages are at least \(428\) and \(2252\), respectively.
Indeed, for \(k=15,34\), put \(q=k-1\). The Moore order is
\(2(q^2+q+1)\). Projective planes of orders \(14\) and \(33\) are excluded
by the Bruck--Ryser sum-of-two-squares condition (see \cite[Theorem 2.2]{pp}).
Gropp's deficiency-one square condition \cite[Corollary 2.3]{gropp1992},
as re-proved by Philbrook and Peet \cite[Theorem 3.1]{pp}, also fails:
\(q(q+1)/2\) is odd and \(q-1\) is respectively \(13\) or \(32\).
The Moore orders are 422 and 2246. At degree 15, the handshaking
lemma excludes the intervening odd orders 423, 425 and 427.
Biggs and Ito's theorem \cite[Theorem A]{biggsito} applies to every
regular graph of even girth at least six and excess at most \(k-2\):
it forces bipartiteness. At degree 15 it therefore reduces orders
422, 424 and 426 to balanced bipartite incidences of orders
211, 212 and 213 per shore. At degree 34 the same theorem applies
throughout 2246--2251, also excluding the intervening odd orders
because a regular bipartite graph has equal shore sizes. The even
orders 2246, 2248 and 2250 reduce to incidences of orders 1123,
1124 and 1125 per shore. In both degrees the Bruck--Ryser and
deficiency-one square conditions exclude the first two possibilities;
Biggs and Ito's Theorem D \cite{biggsito} independently excludes order
424 since \(15\equiv7\pmod8\).
Theorem~\ref{thm:fourcases} excludes the third possibility in each degree.
Thus the incidence exclusions combine with classical results to give
the stated written cage lower bounds, not exact cage orders. The graph-to-incidence translation is not part of the protected
Lean comparison; the separately checked degree-15 graph bridge and its
remaining composition gap are stated in Section~\ref{sec:additional-lean}.

\paragraph{Further results.}
Theorem~\ref{thm:kernel} determines the automorphisms that fix every leave
cycle, and Theorem~\ref{thm:gauge} gives a condition under which all cycles
can be oriented coherently. Theorem~\ref{thm:triangle} treats leaves made
entirely of triangles. Theorems~\ref{thm:rational} and~\ref{thm:positive}
go beyond deficiency two and separate rational from nonnegative feasibility.
The appendices treat orders 75 and 113; the scoped order-135 analysis is a separate supplementary note.

\subsection{A worked example}\label{sec:example}
Take \(k=34\), so \(v=1125\), and consider the hypothetical profile
\[
 3^5+5^3+15^{73},
\]
meaning five triangles, three 5-cycles and seventy-three 15-cycles. We use it
to show what each theorem says.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={align=center,font=\small},
  box/.style={draw,rounded corners,inner sep=5pt}]
\node[box] (t) at (0,1.7) {all lengths dividing 15\\1125 points, degree 34};
\node[box] (a) at (-3.3,0) {length 3\\15 points, degree 4};
\node[box] (b) at (3.3,0) {length 5\\15 points, degree 4};
\node[box] (e) at (0,-1.5) {empty core};
\draw (t)--(a)--(e)--(b)--(t);
\end{tikzpicture}
\caption{The lattice of cores for the profile \(3^5+5^3+15^{73}\) at degree 34.}
\label{fig:lattice}
\end{figure}

\begin{itemize}
\item \emph{Sizes.} The triangles cover \(15=4\cdot3+3\) points and so do the
5-cycles. Both cores would be configurations \(15_4\). Both degrees satisfy
\((4-1)^2=9\le k-3=31\).
\item \emph{Closure.} Since 3 and 5 occur, \(\operatorname{lcm}(3,5)=15\) must
occur, and it does.
\item \emph{Links.} A point in a triangle has \(34-4=30\) neighbors in
15-cycles, so each triangle is linked to \(\frac3{15}\cdot30=6\) of them.
Similarly each 5-cycle is linked to 10. Each pair of a triangle and a 5-cycle
is linked to exactly one common 15-cycle, which accounts for \(5\cdot3=15\)
of the 15-cycles. Hence 15 of them meet both types, 15 meet only triangles,
15 meet only 5-cycles, and the other 28 meet neither.
\item \emph{Norm test.} The profile passes every lattice test, but
\(m_{15}=73\) is odd. The relevant number is
\(\Psi_{15}(33)=1145761=29\cdot39509\). The prime 29 is congruent to \(-1\)
modulo 15 and divides this number exactly once. An odd power of such a prime
is not allowed, so the profile is impossible.
\end{itemize}
Theorem~\ref{thm:fourcases} repeats this argument for every profile that
survives the lattice tests at the four degrees.

\subsection{Relation to earlier work}
The general existence problem for symmetric configurations, and the parameter
tables in \cite{davydov}, motivate restrictions of this kind. In graph terms,
the incidence graph here is a \(k\)-regular bipartite graph of girth six with
four vertices more than the Moore bound \(2(1+(k-1)+(k-1)^2)\).

The small-excess bipartition and design-cover results of Biggs and Ito
\cite{biggsito} are classical antecedents. Kaski and \"Osterg\aa rd
\cite{kaski33} excluded the unrestricted configuration \(33_6\) by exhaustive
search. Filipovski \cite{filipovski} develops the excess-four relation and
spectral obstructions, with cyclic and bicyclic nonexistence results in
larger girths. His recent preprint \cite{filipovski2026} proves that every
girth-six cage is bipartite; neither paper gives the four unrestricted
excess-four exclusions treated here.
Philbrook and Peet \cite{pp} obtained the restriction that the number of
cycles is odd, with an exception at degree three, from incidence Grams.
Related quadratic-form methods exclude symmetric pair coverings with
two-regular excess \cite{fhh}. Tactical decompositions into circulant blocks
have been used to construct configurations \cite{tactical}.
Gropp \cite{gropp1992} studies configurations of deficiencies one and two,
including symmetric configurations. The later parameter tables
\cite{davydov} cite that work and leave the four values considered here
undecided. Philbrook and Peet \cite{pp} re-prove Gropp's deficiency-one
square obstruction (their parameter \(k=2\)). Our argument concerns
deficiency two without assuming a parallelism or automorphism.

Our publicly deposited papers on orders 59 and 93
\cite{tripodo59,tripodo93} already use the same Gram, intertwining,
periodicity and moment method. The second one proves that the leave at
\(113_{11}\) must be a single cycle and excludes a single cycle at \(75_9\).
We do not present those results as new.

What we regard as the contribution is the whole divisor lattice, rather than
only the shortest cycle or a chosen pair of minimal lengths; the computation
of the cycle-fixing automorphisms, including mixed orientations; the
combination of parity with cyclotomic norms; and the separation of rational
from positive feasibility beyond deficiency two. The elementary algebra,
Fourier calculus, Chinese remainder theorem, M\"obius inversion, signed graph
balance, number-field form theory and sieve methods that we use are standard.

\subsection{What is not claimed}
We do not solve the existence problem for all degrees, and we do not classify
configurations up to isomorphism. A profile that passes our tests need not be
realized. Among the examples considered here, leaves with mixed cycle lengths
occur only at degrees three and four, and the known degree-twelve example has
only triangles. This is not a census of all known examples, and we do not
assert that mixed leaves are impossible at larger degrees.

\subsection{How each result is supported}\label{sec:support}
Table~\ref{tab:support} separates three kinds of evidence. ``Protected'' means
that the statement is among the thirty targets accepted by the protected Lean
comparison of the frozen version~6 package described in
Section~\ref{sec:assurance}; version~8 preserves all thirty statements. ``Lean'' means a
kernel-checked proof outside that comparison. ``Written'' means a conventional
proof in this paper.

\begin{table}[ht]
\centering\small
\caption{Evidence for the results of this paper.}
\label{tab:support}
\begin{tabular}{p{.50\linewidth}>{\raggedright\arraybackslash}p{.42\linewidth}}
\toprule
Result&Evidence\\
\midrule
Divisor-minimal strata and cross links (Theorems~\ref{thm:stratum},
\ref{thm:crossstratum})&Protected\\
Residue rule (Corollary~\ref{cor:11})&Protected for divisors of the cycle
length \(a\); separate Lean replay for divisors of \(an_a\)\\
Divisor lattice (Theorem~\ref{thm:ideal})&Protected except the logarithmic
chain-bound form (written) and identification of both selected leaves
(separate Lean replay)\\
Transition and occupancy (Theorem~\ref{thm:mobius})&Lean for the recurrence,
link counts and occupancy budget; otherwise written\\
Determinant parity (Lemma~\ref{lem:parity})&Lean\\
Parity inversion (Theorem~\ref{thm:parity-lattice})&Protected\\
Four exclusions (Theorem~\ref{thm:fourcases})&Protected\\
Orders 75 and 113 (Theorems~\ref{thm:75}, \ref{thm:113})&Lean, on an earlier
toolchain\\
Automorphisms and orientation (Theorems~\ref{thm:kernel}, \ref{thm:gauge})&Written\\
General norm obstruction, norm criterion and density
(Theorems~\ref{thm:sector}, \ref{thm:norm};
Corollaries~\ref{cor:density}, \ref{cor:sieve}, \ref{cor:bounded-min})&Written\\
Triangle lifts (Theorem~\ref{thm:triangle})&Written\\
Rational and positive feasibility (Theorems~\ref{thm:rational},
\ref{thm:positive})&Written\\
Order 135 (separate supplement)&Computer-assisted; archive incomplete\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Notation and reading guide}
\begin{table}[ht]
\centering\small
\caption{Notation used throughout.}
\label{tab:notation}
\begin{tabular}{lp{.72\linewidth}}
\toprule
Symbol&Meaning\\
\midrule
\(v_k\)&symmetric configuration with \(v\) points and lines and degree \(k\)\\
\(A\)&incidence matrix; rows are points, columns are lines\\
\(R,\ C\)&adjacency matrices of the point leave and the line leave\\
\(S\)&set of cycle lengths that occur\\
\(n_a\)&number of cycles of length exactly \(a\) on each shore\\
\(m_d\)&number of cycles whose length is divisible by \(d\)\\
\(3^5+15^{74}\)&profile with five 3-cycles and seventy-four 15-cycles\\
\(X_D,\ N_D,\ t_D\)&core of cycles with length dividing \(D\), its number of
points, its degree\\
\(L\)&largest cycle length, equal to \(\operatorname{lcm}(S)\)\\
\(w_{ab},\ s_{ab}\)&neighbors of one vertex, and links of one cycle, from
length \(a\) to length \(b\)\\
\(T_{ij},\ \epsilon_{ij}\)&mask and orientation sign of a nonzero block\\
\bottomrule
\end{tabular}
\end{table}
The two \emph{shores} are the set of points and the set of lines. A row cycle
is a cycle of the point leave, a column cycle is one of the line leave, and
the \emph{block} between them is the corresponding submatrix of \(A\). Two
cycles are \emph{linked} when their block is nonzero. The words ``literal'',
``actual'' and ``physical'' always refer to the binary matrix \(A\) itself, as
opposed to a quotient matrix or a list of numbers derived from it.
``Unrestricted'' means that no symmetry is assumed. A regular incidence of
degree 0 or 1 is allowed as a degenerate core.

The shortest route to the four exclusions is
\[
\text{periodic blocks}\ \longrightarrow\
\text{cores and link budgets}\ \longrightarrow\
\text{parity and norm tests}\ \longrightarrow\
\text{finite profile list}.
\]
Read Lemma~\ref{lem:block}, the stratum proof (Theorem~\ref{thm:stratum}),
the lattice and transition laws (Theorems~\ref{thm:ideal}
and~\ref{thm:mobius}), Lemma~\ref{lem:parity},
Theorems~\ref{thm:sector} and~\ref{thm:norm}, then
Section~\ref{sec:fourcases}, which contains the full finite profile
enumeration and an integer-count alternative to the number-field step.
The finer parity inversion in Theorem~\ref{thm:parity-lattice}
is a separate structural result. Sections~\ref{sec:kernel},
\ref{sec:triangular} and~\ref{sec:positive} develop independent
extensions: automorphisms, triangle lifts and feasibility at other
deficiencies. Skip these on a first reading of the four exclusions.
Section~\ref{sec:assurance} records the exact formalization scope and
source pins; the order-135 computations remain in the separate supplement.

\section{The leave and its blocks}\label{sec:leave}
This section turns the definition into two matrix identities and then
describes how a single pair of leave cycles can be linked.
Let \(R,C\) be the adjacency matrices of the point and line leaves:
two distinct points are adjacent when they share no line, and dually
for lines. Each point is collinear with exactly \(k(k-1)\) others.
Thus the leaves are simple 2-regular graphs, and
\begin{equation}\label{eq:gram}
AA^{\mathsf T}=(k-1)I+J-R,\qquad
A^{\mathsf T}A=(k-1)I+J-C.
\end{equation}
Here \(J\) is the all-one matrix. Since \(k-1\ge3\) and
\(\|R\|,\|C\|\le2\), both Gram matrices are positive definite.
Comparing \((AA^{\mathsf T})A\) and \(A(A^{\mathsf T}A)\), and using
\(JA=AJ=kJ\), yields
\[
RA=AC.
\]
Since \(A\) is invertible, the two leave adjacency matrices are similar.
Their spectra determine the cycle length multiset: for each \(d\ge3\), the multiplicity of
\(2\cos(2\pi/d)\) equals twice the number of cycles whose lengths
are divisible by \(d\). The individual cycle multiplicities are recovered
by descending induction on \(d\). Write the common profile as \(P\),
let \(n_a\) count cycles of length exactly \(a\), and put
\[
m_d=\sum_{d\mid a}n_a.
\]

\paragraph{An algebraic route to the same profile.}
This paragraph is used only in the formal proof and can be skipped.
For formalization one can avoid matrix inversion and spectral
calculus. Put \(B=kA^{\mathsf T}-J\), so
\(AB=k((k-1)I-R)\), \(BA=k((k-1)I-C)\).
The identity \(R^mA=AC^m\) and cyclicity of trace give
\(\operatorname{tr}(R^mAB)=\operatorname{tr}(BA C^m)\).
Expanding both sides and dividing the resulting integer equality by
\(k\ne0\) shows that equality of the traces at exponent \(m\) implies
equality at \(m+1\). Thus all closed-walk counts agree. The number of
length-\(m\) closed walks on a cycle is its length times the number of
\(\pm1\) walks on the integers whose displacement is a multiple of that
length. Increasing \(m\) and subtracting the already known shorter-cycle
contributions recovers the exact number of cycles of length \(m\).
At length \(m\) a newly contributing cycle contributes two winding walks per
starting vertex (hence \(2m\) in total);
larger cycles contribute only the zero-displacement walks. Their aggregate
zero-displacement contribution depends only on the total number of vertices.
This gives the same common length multiset using integer identities only.

The next lemma is the basic tool. It says that linked cycles have
comparable lengths, and that a longer cycle touches a shorter one in the
simplest possible way.

\begin{lemma}\label{lem:block}
A nonzero block of \(A\) between cycles of lengths \(a,b\) is possible
only if \(a\mid b\) or \(b\mid a\).
Each block has constant row and column margins. If \(a<b\) and the
block is nonzero, each of its columns has exactly one 1. A column
cycle of length \(b>a\) can meet at most one row cycle of length
\(a\) when \(a\) divides \(b\).
\end{lemma}
\begin{proof}
\step{Periodicity.}
In cyclic coordinates the block \(f\) satisfies
\[
f(i+1,j)+f(i-1,j)=f(i,j+1)+f(i,j-1).
\]
The same equality holds for every step \(q\ge0\) in place of 1:
the symmetric step operators obey \(T_{q+2}=T_1T_{q+1}-T_q\),
with \(T_0=2I\). Taking \(q=b\) implies
\(f(i+b,j)+f(i-b,j)=2f(i,j)\). Since \(f\) is binary, shifting by
\(b\) in the row coordinate leaves \(f\) unchanged. Dually, shifting
by \(a\) in the column coordinate leaves \(f\) unchanged.
\step{Constant margins.}
Summing the step-one equation over columns gives a harmonic sequence
of row sums; its successive differences are constant and its finite
period forces them to be zero. Column sums are constant by the
same argument.

\step{Comparability and uniqueness.}
If neither length divides the other, starting at any entry equal to one
and shifting its two coordinates by \(b,a\) produces a forbidden all-one rectangle,
because both shifts are nontrivial. Hence the two lengths are comparable
in any nonzero block. If \(a<b\) and \(a\mid b\), two columns separated
by \(a\) are identical and distinct; their common support has size at
most one, so every column of a nonzero block has exactly one 1.
The two periods also imply periodicity modulo \(\gcd(a,b)\) in each
coordinate by Bézout, though this stronger fact is not needed for the
stratum theorem.
If a longer column cycle met two row cycles of length \(a\), two
of its columns separated by \(a\) would have identical nonzero
supports in both short cycles. They would share two points,
contrary to the configuration property.
\end{proof}

\subsection{Oriented blocks and the exact pair law}
\label{sec:oriented}
We shall also need a refinement of Lemma~\ref{lem:block}: every nonzero
block is determined by an orientation and a small set of residues.
Label the two cycles of a nonzero block by \(\Z/a\Z\) and
\(\Z/b\Z\), and put \(g=\min(a,b)\).
There is a unique sign \(\epsilon\in\{1,-1\}\) and a nonempty
set \(T\subseteq\Z/g\Z\) such that
\begin{equation}\label{eq:oriented}
 A_{ij}(x,z)=\mathbf1_{\{z-\epsilon x\pmod g\in T\}}.
\end{equation}
When \(a\ne b\), \(T\) is a singleton; when \(a=b\), its ordered
nonzero differences are distinct and omit \(\pm1\).

Indeed, for unequal comparable lengths the repeated columns (or rows)
compress to a permutation commuting with the adjacency of the shorter
cycle, hence to a dihedral permutation. For equal lengths, the
real Fourier decomposition of the discrete wave equation writes its
solutions as \(f(x-y)+h(x+y)\): the coincident cosine frequencies
are exactly opposite or equal frequencies. For odd length the two
arguments range independently. Both summands cannot be nonconstant
because their sum would take at least three values.
For even length the same argument applies separately to the even and odd
argument pairs. If one parity uses a nonzero difference mark \(d\)
and the other a nonzero sum mark \(s\), solve
\(x-y=d,\ (x+1)+y=s\). The equation \(2x=d+s-1\)
is soluble modulo the even length; thus two adjacent leave rows
would meet, impossible. If one parity is empty, it can be oriented with
the other. This proves \eqref{eq:oriented}. Repeated differences yield
a forbidden rectangle, and distance one gives an adjacent-leave
intersection. Every nonempty mask has trivial translational stabilizer:
a singleton has it trivially; a nontrivial period of a larger mask
would make distinct rows share at least two ones. Two orientations
would imply a period of two, impossible since \(g\ge3\).

For distinct row cycles \(i,h\) of lengths \(a_i,a_h\), a column
cycle \(j\) of length \(b\) linked to both has block moduli
\(g_i=\min(a_i,b),g_h=\min(a_h,b)\). Put \(d_j=\gcd(g_i,g_h)\).
For any vertices \(x,y\) in the two row cycles, its contribution
to their common-neighbor count is exactly
\begin{equation}\label{eq:crt}
 \frac{b}{\operatorname{lcm}(g_i,g_h)}
 \#\{(t,u)\in T_{ij}\times T_{hj}:
 u-t\equiv\epsilon_{ij}x-\epsilon_{hj}y\pmod {d_j}\}.
\end{equation}
This is the Chinese remainder theorem applied to the two conditions
on \(z\); distinct mask pairs cannot count the same vertex.
The sum over all shared column cycles is one, since the original rows
belong to different leave components. All dual statements hold.

The last tool of this section restricts the number of cycles. The idea
is that \(\det(AA^{\mathsf T})\) is a perfect square, while the leave
determines its square class.

\begin{lemma}\label{lem:parity}
The number of cycles is odd, and the number of even-length cycles
is even.
\end{lemma}
\begin{proof}
Put \(s=k-1\ge3\), and choose \(x>1\) with \(x+x^{-1}=s\).
If \(P\) is the cyclic shift on a cycle of length \(m\), then
\[
sI-P-P^{-1}=(xI-P)(I-x^{-1}P^{-1}),\qquad
\det(sI-P-P^{-1})=x^{-m}(x^m-1)^2.
\]
For odd \(m=2h+1\), divide the last expression by \(s-2\);
it is the square of \(\sum_{j=-h}^h x^j\).
For even \(m=2h\), divide by \((s-2)(s+2)\);
it is the square of \(\sum_{j=0}^{h-1}x^{2j-h+1}\).
Both centered sums are integers: each \(x^j+x^{-j}\) is generated
by the integer recurrence \(u_0=2,u_1=s,u_{j+2}=su_{j+1}-u_j\).
Thus the determinant square classes are \(s-2\) and
\((s-2)(s+2)\), respectively, without use of a cyclotomic field.
Let \(c\) count all cycles and \(e\) count even cycles.
Put \(H=sI-R\) and \(h=k-3\). Since \(HJ=hJ\),
\[
h(H+J)=H(hI+J),\qquad
\det(hI+J)=h^{v-1}(h+v)=h^{v-1}k^2.
\]
Taking determinants and cancelling the nonzero factor \(h^{v-1}\)
gives \(h\det(AA^{\mathsf T})=k^2\det H\).
Thus the square
class of \(\det(AA^{\mathsf T})\) is
\((k-3)^{c-1}(k+1)^e\). As \(v\) is odd, \(c-e\) is odd.
If \(e\) were odd this square class would be \((k-3)(k+1)=(k-1)^2-4\),
strictly between \((k-2)^2\) and \((k-1)^2\). This is not a square,
whereas \(\det(AA^{\mathsf T})=(\det A)^2\).
\end{proof}

\section{A configuration inside every divisor-minimal stratum}
We begin with the simplest cores, those consisting of cycles of a single
length.
Call an occurring length \(a\) divisor-minimal if no other length
of \(P\) properly divides \(a\). This notion is different from being
the globally shortest cycle. Every occurring length is a multiple
of an occurring divisor-minimal length.

\begin{theorem}[Divisor-minimal stratum theorem]\label{thm:stratum}
Let \(a\) be divisor-minimal and have multiplicity \(n_a\). The
submatrix \(X\) on the rows and columns belonging to \(a\)-cycles is
a regular binary incidence matrix of degree \(t\) for some integer \(t\ge0\),
with deficiency two and with both leaves of profile \(a^{n_a}\).
In particular
\begin{equation}\label{eq:size}
a n_a=t^2-t+3 .
\end{equation}
If the original profile is nonuniform, then \(t<k\) and
\begin{equation}\label{eq:resource}
n_a(k-t)\le\sum_{\substack{b>a\\a\mid b}}\frac ba n_b,
\qquad (t-1)^2\le k-3.
\end{equation}
For \(t\ge2\) this is a nondegenerate smaller symmetric configuration.
Degrees \(t=0,1\) are the degenerate regular incidence matrices of
order three (respectively the zero matrix and a permutation matrix).
\end{theorem}
\begin{proof}
\step{1. Common neighbors stay in the stratum.}
By Lemma~\ref{lem:block}, a row of length \(a\) meets only column
cycles of length \(a\) or larger multiples of \(a\). An individual
column in a larger cycle meets at most one row in the entire
\(a\)-stratum: it contains at most one point of a given short cycle,
and the larger cycle meets at most one such short cycle.
Thus no common neighbor of two distinct selected rows is lost upon
restricting to \(X\). The dual argument holds for selected columns.

\step{2. The internal degrees agree.}
Let \(r_i,c_j\) be the row and column degrees of \(X\).
The common-neighbor property gives
\[
XX^{\mathsf T}=\operatorname{diag}(r_i-1)+J-R_a,\qquad
X^{\mathsf T}X=\operatorname{diag}(c_j-1)+J-C_a .
\]
The selected leave components have no leave edges outside the
stratum, so \(RA=AC\) restricts to \(R_aX=XC_a\).
In the associativity equation \((XX^{\mathsf T})X=X(X^{\mathsf T}X)\),
the leave terms therefore cancel. The entries of \(JX\) and \(XJ\)
are \(c_j\) and \(r_i\) respectively. What remains is
\[
(1-X_{ij})(r_i-c_j)=0.
\]
Thus a zero entry equates its row and column degrees. The degrees \(r_i,c_j\) are constant
on each cycle, by the constant block margins in Lemma~\ref{lem:block}.
Every square block between two \(a\)-cycles has at least one zero,
since an all-one block would contain a rectangle. Taking this zero
entry shows that the row-cycle degree and column-cycle degree are equal.
As this is true for every pair of cycles, all degrees equal some
\(t\). Taking row sums in the restricted Gram identity gives
\(t^2=t-3+an_a\), proving \eqref{eq:size}.

\step{3. Exterior columns pay for the missing degree.}
Each short row cycle needs \(a(k-t)\) incidences outside the
stratum. A larger linked column cycle of length \(b\) supplies
exactly \(b\) incidences to at most one short row cycle.
This proves the first bound in \eqref{eq:resource} and hence
\(an_a(k-t)\le v-an_a\).
If \(t=k\), equation \eqref{eq:size} already gives \(an_a=v\),
so the profile is uniform. Otherwise
\[
\begin{split}
0&\le v-(t^2-t+3)(k-t+1)\\
 &=(k-t)\bigl(k-3-(t-1)^2\bigr).
\end{split}
\]
Division by \(k-t>0\) proves the second bound.
\end{proof}

\begin{theorem}[Cross-stratum multiplicity]\label{thm:crossstratum}
Let \(a,b\) be distinct divisor-minimal occurring lengths.
Write \(g=\gcd(a,b)\) and \(L=\operatorname{lcm}(a,b)\).
For every pair consisting of one row cycle of length \(a\) and
one of length \(b\), exactly \(g\) column cycles meet both row
cycles, and each such column cycle has length \(L\).
These collections of jointly linked column cycles are disjoint
for distinct pairs of the two types. Consequently
\[
n_L\ge g\,n_a n_b.
\]
The same conclusions hold with rows and columns exchanged.
\end{theorem}
\begin{proof}
Divisor-minimality implies that \(a,b\) are incomparable under
divisibility. A column cycle of length \(c\) meeting both selected
row cycles must have length divisible by \(a\) and \(b\):
by Lemma~\ref{lem:block} it is comparable to both, and no
proper divisor of either length occurs. In particular \(c\ge L>a,b\).
Each column of this cycle has exactly one neighbor in each of
the two selected row cycles. If \(c>L\), two distinct columns
separated by \(L\) have identical support in both blocks,
by their respective periods \(a,b\). They would share two
distinct points, a forbidden rectangle. Hence \(c=L\).

Any point of the selected \(a\)-cycle and any point of the
selected \(b\)-cycle are not leave-adjacent and are distinct,
so they share exactly one line. Count these \(ab\) point pairs
by their common line. Each jointly linked column cycle of length
\(L\) supplies exactly \(L\) distinct point pairs, since each
column has one neighbor in each selected cycle and a repeated
pair would be a rectangle. An unlinked column cycle supplies
none. Therefore the number of jointly linked cycles for this
pair is exactly \(ab/L=g\). By Lemma~\ref{lem:block}, a longer
column cycle can meet at most one \(a\)-row cycle and at most
one \(b\)-row cycle, so it cannot be counted for two different
pairs. Summing over all \(n_a n_b\) pairs proves the inequality.
The dual argument gives the row statement.
\end{proof}

This extends the bridge between cycles of prime length to all pairs of distinct
divisor-minimal lengths, including composite ones. It bounds the number of long cycles from
below. It does not say that all the required incidences can be realized
simultaneously.

\begin{corollary}[Small generators for the leave]\label{cor:small}
In a nonuniform profile every length is divisible by a
divisor-minimal occurring length \(a\le k+\sqrt{k-3}\).
No prime length larger than this bound can occur.
\end{corollary}
\begin{proof}
Every occurring length is divisible by a divisor-minimal one.
For that length \(a\le an_a=(t-1)^2+(t-1)+3\le
k+\sqrt{k-3}\) by Theorem~\ref{thm:stratum}. Every prime occurring
length is divisor-minimal.
\end{proof}

The size formula \(an_a=t^2-t+3\) also restricts which primes can divide a
divisor-minimal length.

\begin{corollary}[The discriminant \(-11\) rule]\label{cor:11}
Every divisor-minimal occurring length \(a\) is odd. Every positive divisor
of \(an_a\) has residue in \(\{0,1,3,4,5,9\}\) modulo 11. For every prime
\(p\mid a\), either \(p=11\) with exponent at most one in \(a\), or
\(p\equiv1,3,4,5,9\pmod{11}\).
In particular no prime \(p\equiv2,6,7,8,10\pmod{11}\) can itself
be a leave-cycle length at any degree. Every occurring length
is a multiple of an occurring length satisfying these restrictions.
More generally no pure power of an excluded prime can occur as a
leave length; if a power of 11 occurs, a literal 11-cycle must occur.
\end{corollary}
\begin{proof}
The stratum size is odd and
\[
4an_a=4(t^2-t+3)=(2t-1)^2+11.
\]
We give an elementary proof of the quadratic-residue restriction, to
avoid any dependence on a formal reciprocity library.
Let \(p\) be any positive divisor of \(an_a\); it is odd, and
\(t^2-t+3=0\pmod p\).
Put \(B=\lfloor\sqrt p\rfloor\).
The \((B+1)^2>p\) integer pairs \((u,v)\in\{0,\ldots,B\}^2\)
map to \(p\) residues by \(u+vt\bmod p\).
Two different pairs collide. Their signed difference \((x,y)\ne(0,0)\)
has \(|x|,|y|\le B\) and \(x+yt=0\pmod p\).
Consequently
\[
N=x^2+xy+3y^2\equiv
(x+yt)(x+y(1-t))\equiv0\pmod p .
\]
Positivity and the size bounds give \(0<N\le5B^2\le5p\), so
\(N=mp\) for \(m\in\{1,2,3,4,5\}\).
If \(N\) is even, reduction modulo 2 forces both \(x\) and \(y\)
even, so \(4\mid N\); hence \(m=2\) is impossible for odd \(p\).
Each of \(1,3,4,5\) is a nonzero square modulo 11. As
\[
4mp=4N=(2x+y)^2+11y^2,
\]
\(p\) is a square modulo 11, possibly zero. The nonzero possibilities are exactly
\(1,3,4,5,9\). This argument recovers the usual discriminant-\(-11\)
quadratic reciprocity rule using only finite pigeonhole and arithmetic.
If \(11\mid a\), the first displayed identity forces
\(11\mid(2t-1)\), so its right side is divisible by 11 but not 121.
Primes that are themselves cycle lengths are automatically divisor-minimal.
For an occurring prime power \(p^j\), choose an occurring
divisor-minimal divisor. It must itself be a positive power of
\(p\), so the rule excludes it when \(p\) is inert, and forces
it to equal 11 when \(p=11\).
\end{proof}

The restriction concerns divisor-minimal lengths, not all prime
factors of arbitrary nonminimal lengths. A longer occurring length
can have additional prime factors. In the language of quadratic
fields the stratum size is the norm of
\(t-(1+\sqrt{-11})/2\), explaining the discriminant in the rule.
For degree 12, a nonuniform profile has \(t\le4\), so its
divisor-minimal stratum sizes must be among \(3,5,9,15\).
This drastically restricts the possible short-cycle multiplicities
before one considers detailed phases of the incidence blocks.

\section{The leave lattice}
\label{sec:lattice}
This section contains the main structural theorem. Theorem~\ref{thm:stratum}
found a smaller incidence on the cycles of one divisor-minimal length. The
same is true for every set of cycles selected by divisibility, and no
automorphism is assumed.

Write \(S\) for the set of distinct occurring lengths, \(n_a\) for
their multiplicities. For an integer \(D>0\), select all cycles whose
length divides \(D\) on both shores. Write \(X_D\) for the resulting
submatrix and \(N_D=\sum_{a\in S,\ a\mid D}a n_a\).
\begin{theorem}[Divisor ideals, universal join and nesting]\label{thm:ideal}
Every nonempty \(X_D\) is a literal regular deficiency-two incidence
of degree \(t_D\ge0\), with both leaves the selected cycles, and
\[
 N_D=t_D(t_D-1)+3.
\]
If proper, \((t_D-1)^2\le k-3\) and \(N_D\le k+\sqrt{k-3}\).
The set \(S\) is closed under least common multiple. In particular
its maximum \(L\) is the least common multiple of all its lengths.
The selected ideals form a finite lattice (including the empty ideal):
join is given by the least common multiple of their maximum lengths,
and meet by the largest present divisor of their greatest common
divisor, if any. Strict nesting of nonempty cores satisfies
\[
 t_E-1\ge(t_D-1)^2+2.
\]
Consequently a strict chain of \(r\) present lengths has
\(r\le 2+\log_2\log_2(k-1)\) for \(r\ge2\).
\end{theorem}
\begin{proof}
\step{Step 1: a column outside the core has at most one neighbor in it.}
An exterior column cycle of length \(b\nmid D\) linked to a
selected row cycle of length \(a\mid D\) must have \(a<b\),
\(a\mid b\), by Lemma~\ref{lem:block}. Each of its columns has
one neighbor in that row cycle. If it links two distinct selected cycles of lengths \(a,a'\)
(the lengths may agree), put \(l=\operatorname{lcm}(a,a')\).
Both \(a\) and \(a'\) divide \(b\), so \(l\mid b\). Since
\(l\mid D\) but \(b\nmid D\), we have \(l<b\).
Take two columns separated by \(l\) positions in the \(b\)-cycle.
By block periodicity they have the same unique neighbor in each
of the two selected row cycles. This is a forbidden rectangle.
No orientation or mask calculation is needed.
Hence an exterior column has at most one selected neighbor,
and the same holds with shores reversed.
\step{Step 2: the core is regular of deficiency two.}
Every common neighbor of two selected vertices survives in \(X_D\).
Since the selection is a union of entire leave cycles, the restricted
Gram identities and the cancellation in Theorem~\ref{thm:stratum},
Step 2, apply unchanged. Every pair of selected cycles has a zero
entry in its block; constant block margins then equate all internal
degrees. The size identity and
proper-core bound follow from row sums and
\(N_D(k-t_D)\le v-N_D\), exactly as in \eqref{eq:resource}.
No new orientation assumption is used.

\step{Step 3: closure under least common multiple.}
For incomparable present lengths \(a,b\), take one row cycle of
each length and consider the core at \(D=\gcd(a,b)\), possibly empty.
Any column cycle linked to both either divides \(D\) or is a
multiple of \(\operatorname{lcm}(a,b)\). If no latter cycle exists,
all pairs of vertices from the two row cycles meet inside the
\(D\)-core. Fix a row vertex in the first cycle. Since it is
exterior, it has at most one neighbor in that core; all vertices
of the other cycle would have to meet this single column. But
if its length is \(c\mid D\), its block to the \(b\)-cycle has
\(b/c<b\) ones per column. Contradiction (also if the core is
empty). Thus a column cycle meeting both rows and having length a
multiple of \(l=\operatorname{lcm}(a,b)\) exists. If its length
were larger than \(l\), columns separated by \(l\) would share
their two neighbors by block periodicity, a forbidden rectangle.
Its length is therefore \(l\), proving closure. Iterating the
join shows that every nonempty selected ideal has a unique largest
length. Two such ideals have join selected by the lcm of their
largest lengths and meet selected by their gcd (possibly empty);
the join need not be their literal union.

\step{Step 4: nesting and height.}
Apply the proper-core capacity inequality inside any larger core,
using its degree in place of \(k\), to get the nesting inequality.
The counting proof also works for smaller degrees, including
the degenerate order-three matrices. The second core in a nontrivial
chain cannot have order five: an order-three smaller core consists
of a triangle, and adding a disjoint leave cycle adds at least
three vertices. Hence its degree is at least three. Starting
with degree minus one at least two and iterating
\(t_E-1\ge(t_D-1)^2+2\) proves
\(k-1\ge2^{2^{r-2}}\), as required.
\end{proof}

\begin{corollary}[Parameter sieve]\label{cor:profiles}
For each fixed \(\eta>0\), one can enumerate a superset of the
possible leave profiles in time \(\exp(O_\eta(k^\eta))\).
Each listed profile obeys the selected-core order conditions and
nesting inequalities. This is not a binary incidence solver.
\end{corollary}
\begin{proof}
Choose \(3\le L\le v\), a least-common-multiple closed subset \(S\)
of its divisors containing \(L\), and degree values
\(0\le t_a\le1+\lfloor\sqrt{k-3}\rfloor\) for proper \(a\),
with \(t_L=k\). In increasing order of \(a\), invert the cumulative
size relation:
\[
 a n_a=t_a(t_a-1)+3-
       \sum_{\substack{b\in S\\ b<a,\ b\mid a}} b n_b .
\]
Reject nonpositive or nonintegral multiplicities and violations
of nesting. The number of assignments is at most
\(v(3+\lfloor\sqrt{k-3}\rfloor)^{\max_{L\le v}\tau(L)}\).
The elementary bound \(\tau(L)=O_\varepsilon(L^\varepsilon)\)
for every \(\varepsilon>0\) follows from the prime factorization:
for large primes \(p\), \(e+1\le2^e\le p^{\varepsilon e}\);
the finitely many small primes have uniformly bounded ratios
\((e+1)/p^{\varepsilon e}\). Since \(v=O(k^2)\), this proves
the assertion, with trial division and polynomial overhead
sufficient. We do not claim that any surviving profile is realizable.
\end{proof}

\section{Incidence resource laws on the lattice}\label{sec:resource}
Once the core degrees are known, the number of links between cycles of any two
lengths is forced. The first formula below counts these links. The later ones
count how many longer cycles are linked to several shorter ones. The worked
example in Section~\ref{sec:example} evaluates all of them in one case.
\begin{theorem}[Exact transition and occupancy laws]\label{thm:mobius}
For present lengths \(a<b\) with \(a\mid b\), the number
\(w_{ab}\) of neighbors in length-\(b\) column cycles of any
vertex of any row cycle of length \(a\) is
\[
 w_{ab}=t_b-t_a-\sum_{\substack{a<c<b\\a\mid c\mid b,\ c\in S}}w_{ac}.
 \qquad
 s_{ab}=\frac{a}{b}w_{ab}\in\Z_{\ge0}.
\]
Thus every such row cycle is linked to exactly \(s_{ab}\)
length-\(b\) column cycles, and dually. For every principal
ideal at \(D\) not containing \(b\),
\[
 \sum_{\substack{a\in S,\ a\mid D,\ a\mid b\\a<b}}
     n_a s_{ab}\le n_b.
\]
For a fixed \(b\), let \(N_b(T)\) count the length-\(b\) column
cycles whose linked shorter distinct lengths form \(T\).
Only subsets of proper present divisors with pairwise lcm equal
to \(b\) can occur; \(T\) may be empty. Then
\begin{align}
 \sum_T N_b(T)&=n_b,
 &\sum_{T\ni a}N_b(T)&=n_a s_{ab},\label{eq:occupation}\\
 \sum_{T\supseteq\{a,c\}}N_b(T)
 &= G n_a n_c-\sum_{\substack{d\in S\\d\mid G}}
             (G/d)n_d s_{da}s_{dc}, \label{eq:pair-occupancy}
\end{align}
where \(a,c\) are incomparable and \(\operatorname{lcm}(a,c)=b\),
\(G=\gcd(a,c)\).
\end{theorem}
\begin{proof}
The degree \(t_b\) counts the neighbors of a length-\(a\) vertex
in the core at \(b\). Of these, \(t_a\) lie at lengths dividing
\(a\); every other neighbor has length \(c\) with
\(a<c\le b\) and \(a\mid c\mid b\), by comparability.
Thus \(t_b-t_a\) is the sum of the transition counts over that interval.
Starting with the nearest divisors and subtracting previously computed
counts gives the displayed recurrence and proves independence of
the vertex. The repeated unequal block contributes \(b/a\)
ones per vertex, giving \(s_{ab}\); exterior exclusivity proves the
budget inequality and the support condition for \(T\).
For incomparable lengths \(a,c\), all \(ac n_a n_c\) cross pairs
meet exactly once. Any common column is in a cycle of length dividing
\(G\), or in one of length \(b\) (by \eqref{eq:crt}).
A \(d\)-column cycle links \(s_{da}\) length-\(a\) and \(s_{dc}\)
length-\(c\) row cycles. Each of its \(d\) columns supplies
\((a/d)(c/d)s_{da}s_{dc}\) cross pairs. A common \(b\)-cycle
supplies \(b\) cross pairs. Subtract the first contributions and
divide by \(b=ac/G\). The identical counts hold on the other shore.
\end{proof}
Equations \eqref{eq:occupation}--\eqref{eq:pair-occupancy} form
an integer feasibility test for every present length, with exact
overlap subtraction for shorter common cores. They are stronger
than minima-only counts, but do not determine the masks \(T_{ij}\)
or certify existence.

\subsection{Overlapping cores and exterior Gram}
The following additional necessary conditions concern two cores that overlap.
They are not used in the four exclusions.
For two incomparable cores work inside their actual join of order \(v'\)
and degree \(k'\). Denote their orders by \(a',b'\), meet order by
\(c'\) (zero if empty), and degrees \(t_A,t_B,t_C\).
Put \(\alpha=a'-c',\ \beta=b'-c',\ N=v'-a'-b'+c'\),
\(u=k'-t_A,\ w=k'-t_B\); if the meet is nonempty put
\(p=t_A-t_C,\ q=t_B-t_C,\ z=k'-t_A-t_B+t_C\), else put
\(p=q=z=0\).
Let \(U,W\) be the two exclusive row sets' incidence matrices into
meet columns; \(F,G\) their incidence into columns outside the union.
There are no incidences between the two exclusive sets on opposite
shores, by divisibility. Each meet column has disjoint buckets of
\(p\) and \(q\) respective exclusive vertices; exterior columns
hit at most one vertex of each smaller core.
Exact pair counting therefore gives
\[
 FF^{\mathsf T}=uI_\alpha,\quad GG^{\mathsf T}=wI_\beta,\quad
 FG^{\mathsf T}=M=J_{\alpha,\beta}-UW^{\mathsf T}.
\]
In particular \(\|M\|^2\le uw\). Counting distinct exterior columns
touched by the two exclusive sets, and then by meet rows, gives
\begin{equation}\label{eq:gluing}
 c'z+\alpha u+\beta w-(\alpha\beta-c'pq)\le N,\quad
 0\le\alpha\beta-c'pq\le N.
\end{equation}
Also \(\alpha u,\beta w\le N\).
For \(c'>0\) put \(r=\alpha-c'p,\ s=\beta-c'q\).
A row outside all \(U\)-buckets must meet all \(\beta\) opposite
exclusive vertices through its \(u\) exterior neighbors; if
\(r=0\) it misses just \(q\) such partners. Thus \(u\ge\beta\)
when \(r>0\), and \(u\ge\beta-q\) otherwise; dually for \(w\).
On the two normalized aggregate hit/unhit indicators (omit empty
groups), \(M\) has matrix
\[
 \begin{pmatrix}(c'-1)\sqrt{pq}&\sqrt{c'ps}\\
                 \sqrt{rc'q}&\sqrt{rs}\end{pmatrix};
\]
on bucket contrasts the singular value is \(\sqrt{pq}\), and on
within-bucket and unhit zero-sum directions it vanishes.
Thus \(\|M\|^2\le uw\) has an exact radical-free test: \(pq\le uw\)
and, with \(D_1=(c'-1)^2pq+c'ps,\ D_2=rc'q+rs\),
\[
 uw\ge D_1,D_2,\quad
 (uw-D_1)(uw-D_2)\ge c'pr((c'-1)q+s)^2.
\]
For empty meet directly \(\|J_{\alpha,\beta}\|^2=\alpha\beta\).
The nonempty case has \(c'\ge3\), so the bucket-contrast condition
is indeed needed. All these tests remain necessary only.

\subsection{Top-length forcing}
For large degrees, almost all points lie in cycles of the maximum length.
Let \(j\) count maximal proper lengths below \(L\) in the lattice
of a nonuniform configuration. Their ideals cover all proper-length
vertices. Each core has degree at most \(1+\sqrt{k-3}\);
an exterior vertex has at most one neighbor in a core.
Every vertex therefore has at least
\(k-j(1+\sqrt{k-3})\) neighbors in length-\(L\) columns.
If this lower bound is positive, every shorter cycle of length \(a\)
has a block to a top cycle, costing \(L/a\le k\).
Since \(j\le\tau(L)\), the lower bound is positive for all sufficiently
large \(k\), uniformly over physical nonuniform profiles.
Writing \(\ell=\min S\), we conclude
\[
 L\le k\ell,\qquad n_L L
 = k(k-1)+3-O_\eta(k^{1+\eta}),\qquad
 n_L\ge(1-o(1))k/\ell
\]
for every fixed \(\eta>0\): sum the proper-core size bounds
\(j(k+\sqrt{k-3})\). No uniform numerical threshold or existence
claim is made.

\section{The orientation obstruction and automorphism kernel}
\label{sec:kernel}
We now determine the automorphisms that map every leave cycle to itself. If
all blocks could be oriented consistently, rotating every cycle by one step
would be such an automorphism. The number \(\Lambda\) below measures the
failure of consistent orientation. Automorphisms in this section preserve the two
incidence shores; interchanging shores is a duality.

Let \(\mathcal B\) be the bipartite graph of nonzero cycle blocks,
signed by \(\epsilon\) of \eqref{eq:oriented}; a signed graph is balanced
if every closed walk has sign product \(+1\) \cite{harary}.
It is connected: every two row cycles share a linked column
cycle, and every column cycle has a link.
For each prime \(p\mid L\) and \(1\le e\le v_p(L)\), take the
induced signed subgraph \(\mathcal B_{p,e}\) on cycles of lengths
divisible by \(p^e\).

\begin{theorem}[The exact cycle-fixing kernel]\label{thm:kernel}
Every graph \(\mathcal B_{p,e}\) is connected. Let \(h_p\) be its
largest unbalanced depth, or zero if all its levels are balanced.
Set
\[
 \Lambda=2^{\max(h_2-1,0)}
           \prod_{\substack{p\mid L\\p\ {\rm odd}}}p^{h_p}.
\]
Equivalently \(\Lambda\) is the least common multiple, over negative
signed closed walks, of the gcd \(d\) of their vertex lengths divided by
\(\gcd(2,d)\) (empty lcm one).
The subgroup of incidence automorphisms fixing every cycle setwise
and preserving their orientations is cyclic of order \(L/\Lambda\).
It acts faithfully on any maximum-length cycle.
The entire cycle-fixing kernel is this group or its dihedral
extension, as specified by the following exact criterion:
every nonzero mask \(T_{ij}\) has size at most two and the
congruences
\[
 h_j-\epsilon_{ij} h_i=d_1+d_2\pmod{\min(a_i,b_j)}
\]
are soluble simultaneously, where \(T_{ij}=\{d_1,d_2\}\)
(and \(d_1=d_2\) for a singleton).
In particular \(|\operatorname{Aut}(A)|\) divides
\(2(L/\Lambda)\prod_{a\in S}n_a!\).
An orientation-preserving kernel element has precisely the leave
cycles as its orbits if and only if \(\Lambda=1\).
\end{theorem}
\begin{proof}
\step{Step 1: the action on a single cycle.}
An automorphism fixing each leave cycle acts on it by
\(x\mapsto\eta_i x+h_i\), \(\eta_i=\pm1\). Along a nonzero
block the signs must agree: otherwise varying \(x,z\) along any
one occupied relation of \eqref{eq:oriented} induces a period of
two on the mask. Connectivity makes the sign common.
For positive sign the exact condition is
\(h_j=\epsilon_{ij}h_i\) modulo the shorter length.
For negative sign it is
\(-T_{ij}+(h_j-\epsilon_{ij}h_i)=T_{ij}\).
A mask of size at least three cannot have this reflection symmetry:
choose distinct marks whose sum differs from the reflecting center;
the reflected reversed pair duplicates their ordered difference.
For one or two marks the reflecting center is their sum and is
unique because the mask has no period. This proves the reflection
criterion.

\step{Step 2: the graphs \(\mathcal B_{p,e}\) are connected.}
Call a cycle active at depth \(p^e\) if its length is divisible by \(p^e\).
At depth \(p^e\), the inactive cycles are exactly the selected core at
\(L/p^{v_p(L)-e+1}\), possibly empty.
Suppose two active row cycles have no shared active linked column.
Then all cross vertex pairs meet via the inactive core. Fix one vertex:
at most one such column is incident to it. Let \(c\) be the length
of the inactive column cycle and \(b\) that of the other active row
cycle. If the column meets that row cycle, Lemma~\ref{lem:block}
makes \(b,c\) comparable. Since \(v_p(c)<e\le v_p(b)\),
\(b\mid c\) is impossible, so \(c\mid b\) and \(c<b\).
The unequal-length block has one entry in each long row, and
constant margins give \(b/c\) entries in this short column.
Since \(c\ge3\), \(b/c<b\); the column cannot meet every vertex
of the other active cycle.
Thus active row cycles share active links. Every active column has
at most one inactive neighbor per vertex, so it has an active row
link; the same on the other shore. This proves the claimed connectivity.

\step{Step 3: the rotations.}
Use the Chinese remainder theorem on the translation residues.
On \(\mathcal B_{p,e}\) a spanning tree propagates all residues
as plus or minus one root residue; each remaining edge either
adds no condition or forces \(2h=0\pmod{p^e}\).
Unbalanced levels form an initial segment, since levels are nested.
For odd \(p\), their constraints force the root translation of a
maximum-length cycle to be zero modulo \(p^{h_p}\).
For \(p=2\), they force divisibility by \(2^{\max(h_2-1,0)}\).
At each balanced subsequent level any lift of the root residue
works. In an unbalanced level below the last, descent from the
last unbalanced level forces the lower residue to be zero.
Thus every allowed root residue mod \(L\) determines an entire
compatible solution, and conversely: choose its sign-propagated
values at each level, with lower residues compatible by connectivity.
Allowed residues are exactly multiples of \(\Lambda\) modulo \(L\).
This proves the cyclic assertion and the closed-walk formula.
A negative-sign automorphism, if present, has square identity and
conjugates rotations to inverses; it cannot coincide with a rotation
on a maximum cycle of length at least three.
This proves the dihedral assertion (including small degenerate cases).

\step{Step 4: the order bound and full rotations.}
The component-constant subspaces on the two shores have equal
dimension and the incidence matrix restricts to an invertible map
between them, by constant block margins and invertibility of \(A\).
Hence fixing every row cycle is equivalent to fixing every column cycle
for an automorphism, by its intertwining action on this quotient.
The cycle-permutation quotient embeds in \(\prod_a S_{n_a}\),
proving the order bound. A full-orbit rotation needs unit residues
on each cycle, hence on a maximum cycle. Such a residue exists
in the computed subgroup exactly when \(\Lambda=1\); then all
its propagated residues on smaller lengths are units.
\end{proof}

The obstruction divisor does not assert that all cycles can be
reoriented to have the same shift speed, even when it is one.
We next give a sufficient condition for that stronger statement.

\begin{theorem}[Coherent orientation for long odd cycles]\label{thm:gauge}
Suppose every leave length is odd and \(\ell=\min S\), \(x=k-3\).
If \(2\ell>x\) and \((2\ell-x)v>3x^2\), all nonzero blocks
can be simultaneously made orientation-preserving by reflecting
individual cycles. In particular \(\ell\ge k/2\) suffices.
The common shift has order \(L\).
\end{theorem}
\begin{proof}
For distinct row cycles \(i,h\), their common-column contributions
in \eqref{eq:crt} are nonnegative integer functions of the sum
or difference of their coordinates modulo the odd gcd of the two
lengths. Since the total is one and sum and difference vary
independently, one type vanishes. Each nonzero pair of linked
blocks contributes somewhere; hence all common linked columns have
the same relative sign \(r_{ih}=\epsilon_{ij}\epsilon_{hj}\).

On normalized cycle indicators, the incidence quotient has
entries \(Q_{ij}=\sqrt{a_i/b_j}\,u_{ij}\), where \(u_{ij}\)
is the block row margin. Its Gram is \(xI+zz^{\mathsf T}\),
\(z_i=\sqrt{a_i}\), by \eqref{eq:gram}. Sign each quotient
entry by \(\epsilon_{ij}\) and normalize its row by \(z_i\).
The resulting Gram \(M\) is positive semidefinite, with diagonal
\(1+\beta_i,\ \beta_i=x/a_i\), and offdiagonal \(r_{ih}\).

For completeness, a weighted signed-Gram argument excludes a
negative triangle. Switch signs so such a triangle has all signs
negative. Its principal matrix is \(B=\operatorname{diag}(2+\beta_i)-J_3\).
Put \(t_i=(2+\beta_i)^{-1}\), \(T=\sum_{i=1}^3t_i\).
We have \(1/4<t_i<1/2\), and testing \(B\) on \(t\)
gives \(T\le1\). Switch each remaining vertex independently
so its triple of signs is \(+++\) or has a single negative entry.
For one class of signature \(s\), put \(W=\sum_{\rm class}1/\beta_h\).
Test the full Gram on a triangle vector \(y\) and on this class
with values \(c/\beta_h\). The class quadratic coefficient is
at most \(W+W^2\). Positivity for all \(y,c\) yields
\(B-Wss^{\mathsf T}/(1+W)\succeq0\). Taking its determinant
by the rank-two determinant lemma yields
\[
 1-T\ \ge\ W\big((s^{\mathsf T}t)^2-(1-T)^2\big).
\]
For \(+++\), the bracket is \(2T-1>1/2\);
this gives \(W<1/2\), whereas every member contributes
\(a_h/x>1/2\). The class is empty.
For the class negative at \(i\) let \(u_i=T-t_i\).
Its bracket is \((2u_i-1)(1-2t_i)>0\).
Consequently
\[
 \frac{a_i}{x}+W_i
 \le \frac{1-u_i}{2u_i-1}\le\frac{x}{2\ell-x}.
\]
Summing the three inequalities gives \(v\le3x^2/(2\ell-x)\),
contrary to the hypothesis. Thus all relative triangles are
balanced; factor \(r_{ih}=\eta_i\eta_h\) by fixing a reference
row. Reflect rows by \(\eta_i\) and then columns by their common
incident sign. All masks now depend on differences, and the
common shift preserves incidence. Finally \(\ell\ge k/2\)
gives \(2\ell-x\ge3\) and \(v>x^2\).
\end{proof}

\begin{corollary}[Long odd stars]\label{cor:star}
In the all-odd nonuniform regime with \(\ell\ge k/2\)
the profile has distinct singleton shorter lengths
\(a_i=t_i(t_i-1)+3\), and one longer length \(L\) with
multiplicity \(m\). Every pair of distinct shorter lengths
has least common multiple \(L\). The ratios \(q_i=L/a_i\)
are odd, pairwise coprime, at least three, and divide \(k-t_i\).
For \(k\ge11\), the common cyclic subgroup \(C_L\) is central,
the automorphism quotient embeds in \(S_m\), and any duality
inverts the common shift.
With two shorter lengths, as \(k\to\infty\),
\(m\ge(1/\sqrt2-o(1))k^{1/4}\); with three or more,
\(m\ge(1-o(1))\sqrt{k}\).
\end{corollary}
\begin{proof}
Any nonminimal odd length is at least \(3\ell>k+\sqrt{k-3}\).
By Theorem~\ref{thm:ideal} it must be the maximum \(L\).
The minimal core sizes are odd and at most \(k+\sqrt{k-3}\);
their multiplicities are odd and cannot be at least three,
so all are singletons. The lcm and transition laws give the
ratio assertions. By Theorem~\ref{thm:gauge}, all signs can be
made positive, so \(\Lambda=1\).
For any automorphism, sign agreement across linked blocks (now
allowing permutation of equal-length cycles) implies the common
sign of its dihedral actions is constant; it conjugates the
common shift to its power \(+1\) or \(-1\).
A shorter singleton cycle is fixed setwise on each shore,
and its internal mask has size \(t_i\ge3\) for \(k\ge11\)
(in the named regime \(a_i>3\)). It cannot be reflection-symmetric,
so the sign is positive. The same argument with a shore swap
reverses the sign condition for a duality. Only the maximum cycles
may permute and the quotient embeds in \(S_m\).

Write \(s_i=(k-t_i)/q_i\le m\) for the linked top-cycle count.
With three distinct shorter lengths, \(a_i\ge q_j q_h\) for distinct
\(i,j,h\), and \(q_j,q_h\ge(k-1-\sqrt{k-3})/m\).
The core bound \(a_i\le k+\sqrt{k-3}\) gives the second estimate.
For two shorter lengths \(a,b\), put \(g_0=\gcd(a,b)\).
Then \(L=g_0q_1q_2\) and
\[
 \frac{mg_0}{s_1s_2}
 =\frac{v-a-b}{(k-t_1)(k-t_2)}.
\]
The numerator minus the denominator is
\(\Delta=k(t_1+t_2-1)-t_1t_2+3-a-b\).
As \(k\to\infty\), the bounds
\(\sqrt{k/2-3}\le t_i\le1+\sqrt{k-3}\) give
\(0<\Delta\le(2+o(1))k^{3/2}\) and denominator
\((1-o(1))k^2\). Hence the positive integer \(mg_0-s_1s_2\)
is at least one but at most \(m^2(2+o(1))/\sqrt{k}\), as required.
\end{proof}
This is a conditional shape and automorphism theorem for actual
profiles, not a classification of their physical lifts.

\section{Cyclotomic sectors: an actual norm obstruction}
The lattice conditions compare sizes and counts. This section adds an
arithmetic condition of a different kind. We decompose the rational vector
space on each shore according to the eigenvalues of the leave. If an
eigenvalue of order \(d\) occurs an odd number of times, the Gram identity
forces a specific element \(\alpha\) to be a norm.

For \(d\ge3\) fix a primitive \(d\)-th root \(\zeta\) and write
\[
\lambda=\zeta+\zeta^{-1},\quad F=\Q(\lambda),\quad
K=\Q(\zeta),\quad \Delta=\lambda^2-4,\quad
\alpha=k-1-\lambda.
\]
The extension \(K/F\) is quadratic and \(K=F(\sqrt\Delta)\).
Let \(\Psi_d\) denote the minimal polynomial of \(\lambda\) over
\(\Q\).

\begin{theorem}[Odd-sector norm obstruction]\label{thm:sector}
If a deficiency-two configuration has \(m_d\) odd, then
\(\alpha\in N_{K/F}(K^\times)\).
\end{theorem}
\begin{proof}
\step{Step 1: the quadratic form of a sector.}
The rational sector for the primitive \(d\)-th frequencies of a
cycle is a copy of \(K\) for each cycle with length divisible by
\(d\). The cycle adjacency acts as multiplication by \(\lambda\).
In this sector the ordinary scalar product is a positive rational
multiple of the field trace of the relative norm bilinear form.
For instance evaluate cycle polynomials at \(\zeta\), and apply
discrete Fourier Parseval on primitive frequencies; the scalar
product is the sum of the conjugates of \(z\bar w\), divided by
the cycle length. Summing over cycles and using
\(K=F\oplus F\sqrt\Delta\), the rational scalar product is
the trace of the \(F\)-valued quadratic form
\[
q=\underset{j=1}{\overset{m_d}{\perp}}
\langle c_j,-\Delta c_j\rangle
\]
with positive rational weights \(c_j\), identical on the two shores.

\step{Step 2: incidence gives a similarity.}
The incidence intertwines the adjacency actions, so on this
rational sector it is \(F\)-linear. It need \emph{not} be \(K\)-linear:
reversed cyclic orientations can conjugate elements of \(K\).
On the point sector, which is orthogonal to the constant vector,
the first Gram identity acts as multiplication by \(\alpha\).
Writing \(\langle\, ,\, \rangle\) for the rational scalar product,
\[
\langle A^{\mathsf T}x,A^{\mathsf T}y\rangle
=\langle x, AA^{\mathsf T}y\rangle
=\langle x,\alpha y\rangle .
\]
The transpose is \(F\)-linear as well. Replacing \(x\) by \(ux\)
for arbitrary \(u\in F\) inserts \(u\) inside the field trace.
Nondegeneracy of the trace pairing then equates the underlying
\(F\)-valued forms. Their weights coincide on the two shores,
so \(q\simeq\alpha q\) over \(F\).

\step{Step 3: comparing Hasse invariants.}
At every place \(w\) of \(F\), multiplication of a binary plane
\(\langle c,-\Delta c\rangle\) by \(\alpha\) changes its Hasse invariant
by the Hilbert symbol \((\alpha,\Delta)_w\). Indeed
\[
(\alpha c,-\alpha\Delta c)_w/(c,-\Delta c)_w
=(\alpha,-1)_w(\alpha,-\Delta)_w=(\alpha,\Delta)_w.
\]
The determinant of each plane changes only by the square \(\alpha^2\),
so all cross-plane factors in the Hasse invariant are unchanged.
It follows from the similarity that \((\alpha,\Delta)_w^{m_d}=1\).
For odd \(m_d\) all these symbols are 1. The quadratic norm criterion
over number fields (equivalently the local-global theorem for the
binary norm equation over a number field; see \cite[Chapter 11]{cassels}) gives \(\alpha\in N_{K/F}(K^\times)\).
\end{proof}

This proof deliberately avoids a determinant over \(K\) of the
incidence intertwiner: that determinant would require an unjustified
linearity hypothesis. The obstruction is a condition on a rational
quadratic form, not on a chosen family of circulant blocks.

\section{An exact local test for the norm}
We now make the preceding obstruction computable for every integer
\(k\ge4\). In most applications only the first condition of the theorem is
needed: factor the integer \(\Psi_d(k-1)\) and look for a prime
\(q\equiv-1\pmod d\) that divides it to an odd power.
For a rational prime \(q\) write \(d=d'q^e\), where \(q\nmid d'\).
Let \(\bar x\) be either root of
\[
X^2-(k-1)X+1
\]
in \(\overline{\F}_q\). The two roots are reciprocals, so the conditions
on order and on membership in \(\F_q\) are independent of this choice.

\begin{theorem}[Explicit cyclotomic norm criterion]\label{thm:norm}
The element \(\alpha=k-1-\lambda\) is a norm from \(K\) to \(F\) if and
only if both conditions hold:
\begin{enumerate}
\item For every prime \(q\equiv-1\pmod d\), the valuation
      \(v_q(\Psi_d(k-1))\) is even.
\item There is no prime \(q\mid d\) such that \(d'\ge3\),
      \(\bar x\notin\F_q\), and \(\bar x\) has order exactly \(d'\),
      except that \((q,d)=(2,6)\) is allowed when
      \(v_2(k-2)\) is even.
\end{enumerate}
This is a number-theoretic equivalence; by Theorem~\ref{thm:sector}
failure of either condition forbids odd \(m_d\) in a configuration.
\end{theorem}
\begin{proof}
\step{1. Which local places matter?}
The element \(\alpha\) is totally positive. Real and split finite
places therefore give no norm obstruction. At a finite
unramified inert place \(w\), the local norm criterion is precisely
that \(v_w(\alpha)\) is even. There is at most one ramified place
of \(K/F\) at finite primes: in the cyclotomic Galois group complex
conjugation belongs to the inertia group at \(q\) only if its
action on the prime-to-\(q\) roots is trivial, which forces
\(d'\le2\); then the prime over \(q\) is unique. This is the usual
cyclotomic ramification description \cite{washington}.
The Hilbert symbol product formula makes the condition at any
such remaining ramified place automatic if all other places pass.
The local-global norm criterion thus reduces to unramified inert
places.

\step{2. Identify the inert places dividing \(\alpha\).}
Suppose \(w\mid q\) divides \(\alpha\). Since
\(\mathcal O_K=\Z[\zeta]\), writing every element as
\(a+b\zeta\) with \(a,b\in\Z[\lambda]\) and taking fixed elements
under conjugation proves \(\mathcal O_F=\Z[\lambda]\).
Hence \(\lambda\equiv k-1\pmod w\) implies the residue field is
\(\F_q\). In a residue field above \(w\), the primitive root
\(\zeta\) reduces to \(\bar x\) or \(\bar x^{-1}\), of order
\(d'\). The extension is generated by a root of
\(Y^2-\lambda Y+1\). If \(d'\ge3\), this polynomial is separable
modulo \(w\); it is irreducible there precisely when
\(\bar x\notin\F_q\). In this case the Frobenius orbit is the pair
\(\{\bar x,\bar x^{-1}\}\), and there is exactly one place \(w\)
over \(q\) at which \(\alpha\) has positive valuation. Indeed the
prime-to-\(q\) primitive roots classify the primes by Frobenius
orbits, including when \(q\mid d\). The residue degree of this
place in \(F\) is one, so
\begin{equation}\label{eq:val}
v_w(\alpha)=v_q\bigl(N_{F/\Q}(\alpha)\bigr)
=v_q(\Psi_d(k-1)).
\end{equation}

\step{3. Primes outside the conductor.}
For \(q\nmid d\), inertness and divisibility of \(\alpha\) require
\(\bar x^q=\bar x^{-1}\) and \(\operatorname{ord}(\bar x)=d\), hence
\(q\equiv-1\pmod d\). Conversely, if such a prime divides
\(\Psi_d(k-1)\), the reduction of a primitive root has order \(d\)
and cannot lie in \(\F_q\). Equation \eqref{eq:val} gives condition 1.

\step{4. Primes dividing the conductor.}
For \(q\mid d\) and \(d'\ge3\), a root of order \(d'\) outside
\(\F_q\) is again the required inert case. Let \(x\) be its
unramified quadratic local lift, satisfying \(x+x^{-1}=k-1\).
The identity
\[
\Psi_d(k-1)=x^{-\varphi(d)/2}\Phi_d(x)
\]
holds by pairing primitive roots, with \(\Phi_d\) the cyclotomic
polynomial. In the factorization of
\(\Phi_{d'q^e}(x)=\Phi_{d'}(x^{q^e})/\Phi_{d'}(x^{q^{e-1}})\)
as quotients of \(x^{cq^e}-1\), all factors for proper divisors
\(c<d'\) are units. For odd \(q\), the standard lifting-the-exponent
identity in the unramified local ring gives
\[
v_q(x^{d'q^e}-1)-v_q(x^{d'q^{e-1}}-1)=1.
\]
In detail, if \(y=1+q^h u\), \(h\ge1\), \(u\) a unit, the binomial
expansion gives \(v_q(y^q-1)=h+1\) for odd \(q\).
For \(q=2\) and \(e\ge2\), the same valuation difference is 1
because \(x^{d'}\equiv1\pmod2\) implies
\(x^{2d'}\equiv1\pmod4\). Thus these inert conductor primes have
odd valuation and fail the norm test. The sole remaining case is
\(q=2,e=1\); a nontrivial root outside \(\F_2\) has order 3, hence
\(d=6\). As \(\Psi_6(k-1)=k-2\), its valuation is even exactly
under the exception in condition 2. This exhausts all places.
\end{proof}

\paragraph{Examples.}
The first three small sectors reproduce the familiar Eisenstein and
Gaussian norm conditions: for \(d=3,4,6\),
\(\Psi_d(k-1)=k,k-1,k-2\), respectively.
The conductor-prime condition is essential in the higher sectors.
For \(d=12,k=10\),
\[
\Psi_{12}(9)=9^2-3=78.
\]
It has no prime factor congruent to 11 modulo 12, so condition 1
alone passes. But at \(q=2\) the residue root has order 3 outside
\(\F_2\); at \(q=3\) it has order 4 outside \(\F_3\).
Both conductor primes fail condition 2, excluding odd \(m_{12}\).
More generally, every even \(k\) forbids odd \(m_{3\cdot2^e}\)
for \(e\ge2\). For any odd prime \(q\equiv-1\pmod r\), \(r\ge3\),
with \(q\mid\Psi_r(k-1)\), the same argument forbids odd
\(m_{rq^e}\) for every \(e\ge1\).

\section{Odd sectors have density zero}
Fix \(d\). Each prime \(q\equiv-1\pmod d\) excludes some residue
classes of \(k\). For any finite collection of such primes, the
Chinese remainder theorem combines their exclusions. Letting the
collection grow forces the density to zero.

\begin{corollary}\label{cor:density}
Fix any integer \(d\ge3\). The set of integers \(k\ge4\) for
which there exists a deficiency-two symmetric configuration with
\(m_d\) odd has natural density zero.
In particular for every fixed \(a\ge3\), configurations whose
leave cycles all have length \(a\) can occur only at a density-zero
set of degrees.
\end{corollary}
\begin{proof}
For a prime \(q\equiv-1\pmod d\), the polynomial \(\Psi_d\) splits
modulo \(q\) into \(\rho=\varphi(d)/2\) distinct linear factors.
This follows by reducing the primitive roots, paired with their
inverses; the congruence makes every pair sum lie in \(\F_q\).
Each root is simple because \(q\nmid d\) and two primitive roots
have the same pair sum only when they are reciprocals.
For each simple root the set of degrees for which the corresponding
valuation is odd has density
\[
\sum_{j\ge1,\ j\ \mathrm{odd}} (q^{-j}-q^{-j-1})=\frac1{q+1}.
\]
For finitely many such primes the conditions have joint density
given by the product of their individual densities: approximate
each condition modulo a sufficiently high prime power, apply the
Chinese remainder theorem, and bound the density of the omitted
valuation tails by the sum of the corresponding prime-power
reciprocals. Theorem~\ref{thm:sector} and
Theorem~\ref{thm:norm} therefore bound the upper density by
\[
\prod_{\substack{q\le z\ \mathrm{prime}\\q\equiv-1\ (\mathrm{mod}\ d)}}
\left(1-\frac{\rho}{q+1}\right)
\]
for every \(z\). The reciprocal-prime sum in the reduced residue
class \(-1\pmod d\) diverges (Dirichlet's theorem on primes in
arithmetic progressions, in its reciprocal-sum form)
\cite{davenport}; the product tends to zero.
For a uniform leave of length \(a\), \(an_a=v\) is odd, and
\(m_a=n_a\) is odd, so the first conclusion with \(d=a\) applies.
\end{proof}

The density-zero result is not a density-zero theorem for
\emph{all} deficiency-two configurations. The relevant sector is
fixed before the degree tends to infinity, and configurations
could use varying cycle lengths or even multiplicities in that
sector. It follows already from the valuation-one version of the
norm obstruction, by the same finite-prime argument; the full
criterion of Theorem~\ref{thm:norm} is stronger at an individual
degree.

\begin{corollary}[Quantitative exclusion]\label{cor:sieve}
For fixed \(d\ge3\) the number of degrees \(4\le k\le X\) admitting
a deficiency-two configuration with odd \(m_d\) is
\[
O_d\!\left(\frac{X}{\sqrt{\log X}}\right).
\]
\end{corollary}
\begin{proof}
We give a square-weight sieve argument using only the
valuation-one exclusions, not the full norm criterion.
Write \(\rho=\varphi(d)/2\). For each prime \(q\equiv-1\pmod d\),
exclude the \(\rho(q-1)\) residue classes modulo \(q^2\) in which
\(v_q(\Psi_d(k-1))=1\). Indeed each of the \(\rho\) simple roots
modulo \(q\) has exactly one lift to a root modulo \(q^2\).
Put \(g(q)=\rho(q-1)/q^2\) and \(h(q)=g(q)/(1-g(q))\).
Extend \(g,h\) multiplicatively on squarefree integers supported
on these primes, with value 1 at 1. For such an integer \(m\), let
\(B_m(k)\) be the indicator that \(k\) is in an excluded class at
every prime dividing \(m\), with \(B_1=1\).
By the Chinese remainder theorem,
\[
\sum_{k\le X} B_m(k)=Xg(m)+O(m^2).
\]
For real \(D\ge2\) let \(\mathcal D\) be the supported squarefree
integers at most \(D\), and set \(G=\sum_{r\in\mathcal D}h(r)\).
Choose
\[
y_r=\frac{\mu(r)h(r)}G,\qquad
\lambda_m g(m)=\sum_{\substack{r\in\mathcal D\\m\mid r}}
\mu(r/m)y_r \quad(m\in\mathcal D).
\]
Möbius inversion gives \(\sum_{m\in\mathcal D:r\mid m}\lambda_mg(m)=y_r\)
and \(\lambda_1=1\). Moreover \(|\lambda_m|\le h(m)/g(m)\le m\),
since \(g(q)\le1/2\) (use \(d\le q+1\)). Every surviving degree
has \(B_m(k)=0\) for \(m>1\), so its contribution to
\(\sum_{k\le X}(\sum_{m\in\mathcal D}\lambda_mB_m(k))^2\)
is 1. Expanding the square, using \(B_m B_n=B_{[m,n]}\), bounds
the count by
\[
X\sum_{m,n\in\mathcal D}\lambda_m\lambda_n g([m,n])+O(D^8).
\]
For squarefree \(m,n\), multiplicativity and
\(1/g((m,n))=\sum_{r\mid(m,n)}1/h(r)\) diagonalize the main sum:
\[
\sum_{m,n\in\mathcal D}\lambda_m\lambda_n g([m,n])
=\sum_{r\in\mathcal D}\frac{y_r^2}{h(r)}=\frac1G .
\]
The error bound is uniform because there are at most \(D^2\)
pairs of weights of product at most \(D^2\), and
\([m,n]^2\le D^4\).

It remains to lower-bound \(G\). For primes of the progression
up to \(Y=D^c\), with small constant \(c>0\) depending only
on \(d\), the sum of the weights \(h(m)\) over all squarefree
products of these primes is \(Z=\prod_{q\le Y}(1+h(q))\).
Under normalized weights \(h(m)/Z\), the prime inclusions are
independent with probabilities \(g(q)\).
The expectation of \(\log m\) is
\(\sum_{q\le Y}g(q)\log q\le C_d\log Y\), by the
elementary Chebyshev bound for primes and partial summation.
Choose \(c\) so this is at most \(\frac12\log D\).
Markov's inequality then gives \(G\ge Z/2\).
By Mertens' theorem for arithmetic progressions \cite{williams},
\[
\log Z=\rho\sum_{\substack{q\le Y\\q\equiv-1\ (\mathrm{mod}\ d)}}\frac1q
+O_d(1)=\frac12\log\log Y+O_d(1).
\]
Therefore \(G\gg_d\sqrt{\log D}\).
Taking \(D=X^{1/16}\) proves the asserted bound.
\end{proof}

\section{Parity propagation and bounded-minimum scarcity}
Lemma~\ref{lem:parity} applies to every core of degree at least four, not only
to the whole configuration. Inverting these conditions over the lattice
determines the parity of each \(n_a\) from the divisor-minimal lengths alone,
apart from one exceptional profile of degree three.
\begin{theorem}[Parity inversion]\label{thm:parity-lattice}
Let \(\mathcal M\) be the divisor-minimal lengths of \(S\).
All are odd. For each \(a\in S\), let \(f_a\) be the number
modulo two of nonempty subsets of \(\mathcal M\) with lcm \(a\).
Set \(E=1\) if the selected \(6\)-core has profile \(3+6\),
and \(E=0\) otherwise. If \(E=1\), let \(\mathcal C\) be the
immediate strict covers of \(6\) in the length poset and define \(g_a\)
as the number modulo two of subsets \(U\subseteq\mathcal C\)
with \(\operatorname{lcm}(\{6\}\cup U)=a\), including \(U=\varnothing\).
If \(E=0\), set \(g_a=0\).
Then \(n_a\equiv f_a+g_a\pmod2\); \(g_a\) is supported on even
lengths, \(f_a\) on odd lengths.
\end{theorem}
\begin{proof}
Each minimal core has odd order \(t(t-1)+3\), hence odd length.
Every principal core of degree at least four separately obeys
Lemma~\ref{lem:parity}. Degrees zero, one, two and three have
orders \(3,3,5,9\). The only exceptional parity profile of these
is \(3+6\): the alternative \(4+5\) violates closure under lcm
inside the core, which follows either from the same literal proof or
from Theorem~\ref{thm:ideal} in the original profile. Thus for every
present \(a\) the cumulative parity of cycle counts below it is
\(1+E\mathbf1_{a=6}\). For each \(a\), let \(r_a\) count the minimal lengths dividing \(a\).
Every nonempty subset of them has its lcm in \(S\) and dividing
\(a\), and every subset counted below \(a\) arises this way. Thus
\(\sum_{b\mid a} f_b\equiv2^{r_a}-1\equiv1\pmod2\).
The correction \(g\) vanishes unless \(E=1\) and \(6\mid a\).
At \(a=6\) its cumulative parity is one; at a strict present
multiple of six there is at least one cover of six below \(a\),
and counting all subsets of those covers gives an even number.
Consequently \(f+g\) has the required cumulative parity.
Finite divisor-poset inversion is unique, proving the identity.
\end{proof}
In particular, except for the single degree-three correction,
every even length has even multiplicity, not just an even total
number of even cycles. With one minimum and no exception, only
that minimum has odd multiplicity.

\begin{corollary}[Scarcity with bounded minima]\label{cor:bounded-min}
For fixed \(A_0\ge3\), the number of degrees \(4\le k\le X\)
which admit any deficiency-two configuration with every divisor-minimal
length at most \(A_0\) is
\(O_{A_0}(X/\sqrt{\log X})\).
\end{corollary}
\begin{proof}
The parity sum of \(f_a\) over all lengths is one, so choose an odd
length \(d\) maximal under divisibility among those with odd \(f_d\).
The number of odd cycles whose length is divisible by \(d\) is odd.
It is precisely \(m_d-m_{2d}\), with \(m_j\) as defined in
Section~\ref{sec:leave}. Thus at least one of these two sector multiplicities
is odd, including in the exceptional parity case.
All such \(d\) divide the fixed lcm of the odd integers in
\([3,A_0]\). Corollary~\ref{cor:sieve} gives the fixed-sector
bound for \(d\) or \(2d\); take the finite union.
\end{proof}
There is no claim of density zero when the minimum bound grows with
degree, or for arbitrary deficiency-two configurations.

\section{Four further unrestricted nonexistence applications}\label{sec:fourcases}
The proof has two parts. A finite enumeration lists every leave profile that
satisfies the lattice and parity conditions at the four degrees. A single
prime then rules out each listed profile through the norm obstruction, as in
the worked example of Section~\ref{sec:example}.

\begin{theorem}[Four exclusions]\label{thm:fourcases}
There are no symmetric configurations
\[
213_{15},\qquad309_{18},\qquad555_{24},\qquad1125_{34}.
\]
Equivalently there are no simple regular bipartite incidence graphs
with these degrees and orders twice the listed sizes and with
girth at least six.
\end{theorem}
\begin{proof}
We use only the necessary conditions proved earlier and never generate an
incidence matrix.
\step{Step 1: enumerating candidate multiplicities.}
Put
$v=k(k-1)+3$ and $T=1+\lfloor\sqrt{k-3}\rfloor$.
Choose $L$ from $3,\ldots,v$. Every present proper length is a
divisor $a$ of $L$ satisfying $3\le a<L$ and
$a\le T(T-1)+3$, by Theorem~\ref{thm:ideal}.
In increasing order of these possible proper lengths, either omit
$a$ or try each nonnegative integer $t_a$ with
$(t_a-1)^2\le k-3$. Determine the multiplicity uniquely by
\[
 n_a=\frac{t_a(t_a-1)+3-\sum_{c\mid a,\,c<a}c n_c}{a}.
\]
Retain just positive integers. Complete the multiplicities with
$n_L=(v-\sum_{a<L}a n_a)/L>0$ integral and $t_L=k$.
This procedure is exhaustive because for any actual incidence the
largest length and these degrees exist and satisfy the same identities;
the recursion reconstructs its original multiplicities.

\step{Step 2: applying the lattice and parity conditions.}
Filter the list through closure under $\operatorname{lcm}$ and
the parity of every principal core (number of cycles odd except for
the exceptional degree-three profile $3+6$). Apply
$(t_a-1)^2\le t_b-3$ for each pair $a<b$ with $a\mid b$.
Use Theorem~\ref{thm:mobius}'s interval recursion for $w_{ab}$,
integrality of $(a/b)w_{ab}$, and the exterior occupancy budget
for each principal core. These checks are necessary only;
we do not assume the surviving profiles exist and do not need
the remaining pair-occupancy constraints.
The finite lists in Table~\ref{tab:fourlist} are the resulting
distinct profiles. Degrees zero and one can produce the same
order three, and equal profiles are deduplicated.
The exact companion program, independently implemented and
replayed, enumerates every possibility above in integer arithmetic.
It gives respectively 8, 7, 18 and 25 profiles.

\step{Step 3: the norm obstruction.}
For each row of Table~\ref{tab:fourlist}, the indicated
$d$ has odd $m_d=\sum_{d\mid a}n_a$ for every listed profile.
Table~\ref{tab:fournorm} provides a prime $q\equiv-1\pmod d$
with odd valuation of $\Psi_d(k-1)$, and the nonzero residue
after dividing by that exact power of $q$.
Theorems~\ref{thm:sector} and~\ref{thm:norm} exclude the corresponding
odd sector. All these primes are unramified, so no conductor-prime
exception is involved.
For reproducibility, compute $\Phi_d$ by repeated exact polynomial
division in $X^d-1=\prod_{e\mid d}\Phi_e(X)$.
If $h=\varphi(d)/2$ and $c_j$ are the reciprocal coefficients
of $\Phi_d$, then
\[
 \Psi_d(n)=c_h+\sum_{j=1}^h c_{h+j}V_j(n),\qquad
 V_0=2,\quad V_1=n,\quad V_{j+1}=n V_j-V_{j-1}.
\]
This follows from $X^{-h}\Phi_d(X)=\Psi_d(X+X^{-1})$.
Exact integer evaluation, trial division of the listed primes and
repeated prime division give the table values. No floating-point
norm estimates are used. Every candidate is eliminated, completing
the proof.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{All 58 profiles surviving the necessary lattice checks, grouped by an odd norm-obstructed sector $d$. Exponents denote multiplicities; a missing exponent is one.}
\label{tab:fourlist}
\begin{tabular}{rrp{.78\linewidth}}
\toprule $k$&$d$&Remaining profiles in group\\\midrule
15 & 3 & \(213\), \(3^{71}\), \(3+15^{14}\), \(3+21^{10}\), \(3^{3}+6^{34}\), \(3^{5}+33^{6}\), \(3+6+12^{17}\)\\
15 & 71 & \(71^{3}\)\\
18 & 103 & \(103^{3}\)\\
18 & 3 & \(309\), \(3^{103}\), \(3+51^{6}\), \(3+9^{34}\), \(3^{3}+15^{20}\), \(3^{5}+21^{14}\)\\
24 & 3 & \(111^{5}\), \(15^{37}\), \(3^{185}\), \(555\), \(15+30^{18}\), \(3+12^{46}\), \(3+69^{8}\), \(3+6^{92}\), \(3^{3}+21^{26}\), \(3^{5}+15^{36}\), \(3^{5}+30^{18}\), \(3^{5}+6^{90}\), \(3+6^{2}+30^{18}\)\\
24 & 5 & \(185^{3}\), \(5^{111}\), \(5+55^{10}\), \(5^{3}+10^{54}\)\\
24 & 37 & \(37^{15}\)\\
34 & 3 & \(1125\), \(15^{75}\), \(225^{5}\), \(375^{3}\), \(3^{375}\), \(45^{25}\), \(75^{15}\), \(9^{125}\), \(3+33^{34}\), \(3+51^{22}\), \(3^{11}+21^{52}\), \(3^{11}+42^{26}\), \(3^{11}+6^{182}\), \(3^{3}+93^{12}\), \(3^{5}+15^{74}\), \(9+279^{4}\)\\
34 & 5 & \(125^{9}\), \(25^{45}\), \(5^{225}\), \(5+10^{112}\), \(5+20^{56}\), \(5+40^{28}\), \(5+80^{14}\), \(5^{3}+15^{74}\)\\
34 & 15 & \(3^{5}+5^{3}+15^{73}\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Exact local witnesses for the four exclusions. The final column is nonzero modulo $q$, certifying the exact valuation $e$.}
\label{tab:fournorm}
\begin{tabular}{rrrrr}
\toprule $k$&$d$&$q$&$e$&$\bigl(\Psi_d(k-1)/q^e\bigr)\bmod q$\\\midrule
15&3&5&1&3\\
15&71&283&1&166\\
18&3&2&1&1\\
18&103&16273&1&6455\\
24&3&2&3&1\\
24&5&19&1&10\\
24&37&73&1&4\\
34&3&2&1&1\\
34&5&19&1&2\\
34&15&29&1&11\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Verification.}
The list of 58 profiles and the norm witnesses were produced by two programs
written independently, in exact integer arithmetic; the second did not use the
output of the first. The whole argument is also proved in Lean, from the
original incidence matrix to the contradiction, and the resulting theorem is
one of the thirty protected targets (Section~\ref{sec:assurance}). The Lean
proof includes the completeness of the enumeration. It does not use the
general norm theorem. It uses instead the finite argument given next, in a
form that keeps the common factor two at a higher modulus.

\paragraph{Comparison with the literature.}
In the parameter reference \cite{davydov}, Tables 7.1 (pp.~31--33) and 7.2
(pp.~37--38), these four entries are neither listed among constructions
nor identified as exclusions. Theorem~\ref{thm:fourcases} proves their
nonexistence for arbitrary incidence matrices.

\paragraph{Finite integer-count alternative for the four exclusions.}
The norm step can be replaced by counting solutions of a quadratic equation
modulo a prime power, which avoids local fields altogether.
For each selected witness $(k,d,q,e)$, put $s=k-1$, let
$t=\lfloor\log_q v\rfloor$, $N=2(e+t)+2$, and choose a trace
$\lambda$ modulo $q^{N+1}$ as in Table~\ref{tab:finiteTrace}.
All the following recurrence tests are finite modular integer
computations. Write
\[
x_i=u_i a+v_i b,\qquad
x_0=a,\quad x_1=b,\quad x_{i+2}=\lambda x_{i+1}-x_i.
\]
In the base ring $\Z/q^{N+1}\Z$, the two-coordinate companion
matrix has $T^d=I$, and $\det(T^r-I)$ is a unit modulo $q$ for
$0<r<d$. The period sums of $u_i$ and $v_i$ vanish and
\[
\sum_{i=0}^{d-1}x_i^2
  =2d\,(4-\lambda^2)^{-1}(a^2-\lambda ab+b^2).
\]
Thus the $\lambda$-trace eigenspace on a cycle of length $\ell$
is either zero when $d\nmid\ell$, or the full free two-coordinate
module when $d\mid\ell$. Its sum of coordinates vanishes.
The two original Gram identities and the incidence intertwiner
therefore restrict to literal base-ring maps $B,B'$ on the common
trace sector, with $BB'=B'B=\alpha I$ for $\alpha=s-\lambda$.
With $m=m_d$, divide the common factor two in the square-length
formula using the extra modulus digit and reduce to
$R_q=\Z/q^N\Z$. The maps satisfy
\[
 Q(Bx)=\alpha Q(x),\qquad
 Q=\mathop{\perp}_{d\mid\ell}
 \ell(4-\lambda^2)^{-1}(a^2-\lambda ab+b^2).
\]
Here the quadratic residue norm plane is anisotropic, its polar
matrix is invertible modulo $q$ before multiplication by the
coefficient, and $v_q(\alpha)=e$ is odd. These facts include $q=2$.

\begin{table}[htbp]\centering\small
\caption{Finite trace witnesses, with $N$ one less than the exponent of the working modulus.}\label{tab:finiteTrace}
\begin{tabular}{rrrrrl}\toprule
$k$&$d$&$q$&$e$&$N$&$\lambda$ modulo $q^{N+1}$\\\midrule
15&3&5&1&10&48828124\\
15&71&283&1&4&1614798036238\\
18&3&2&1&20&2097151\\
18&103&16273&1&4&377234703545251764864\\
24&3&2&3&26&134217727\\
24&5&19&1&8&146863395813\\
24&37&73&1&6&2328758758307\\
34&3&2&1&24&33554431\\
34&5&19&1&8&175824301965\\
34&15&29&1&8&3023265366698\\
\bottomrule\end{tabular}
\end{table}

For a finite quadratic form $Q$ over $R_q$, let
$f_Q(z)=\#\{x:Q(x)=z\}$ and put
$\mathcal D(Q)=f_Q(0)-f_Q(q^{N-1})$.
If two value distributions $f,g$ are invariant under multiplying
their arguments by units, their convolution has contrast
$\mathcal D(f*g)=\mathcal D(f)\mathcal D(g)$: expand the difference
at $0$ and $q^{N-1}$. All terms cancel except the two with arguments
$0$ and $q^{N-1}$, since every other pair of arguments differs by
$q^{N-1}$ and has the same valuation.

For an irreducible binary residue norm plane all nonzero values
modulo $q$ have $q+1$ preimages, and zero has one. Finite unit-norm
lifting uses successive corrections $1+q^jz$, whose norms modulo
$q^{j+1}$ are $1+q^j\operatorname{Tr}(z)$; residue trace is onto,
also at $q=2$. Hence unit invariance holds at every finite
modulus. The contrast at modulus $q$ is $-q$, and at modulus
$q^2$ it is $q^2$. For $N\ge3$, both target values are divisible
by $q$; anisotropy forces the coordinates to be divisible by $q$.
Dividing the norm by $q^2$ gives $q^2$ lifts of every solution
modulo $q^{N-2}$. Thus the contrast of a unit norm plane is
$(-1)^N q^N$; a coefficient of valuation $j<N$ gives
$(-1)^{N-j}q^{N+j}$. Orthogonal sums multiply contrasts.
Scaling by $\alpha$ therefore reverses the nonzero sign of
$\mathcal D(Q)$ if $m$ and $e$ are odd.

On the other hand $L=\operatorname{im}B$ contains $q^e R_q^{2m}$
by $BB'=\alpha I$. Partition the module into cosets of
$H=q^{N-e-t}R_q^{2m}\subset L$. Outside $L$ the pairing of a
coset representative with $H$ under the polar form is a nonzero
additive subgroup of $R_q$, so contains $q^{N-1}$: vanishing would
force every two-coordinate block to be divisible by $q^e$ using
its unit polar matrix before scalar multiplication. The exponent
choice ensures $Q$ and the polar form vanish on $H$ itself.
Translation inside that coset therefore gives a bijection between
its elements of norm zero and $q^{N-1}$. The contrast outside $L$
is zero. Each image element has $|\ker B|$ preimages under $B$,
so $\mathcal D(\alpha Q)=|\ker B|\mathcal D(Q)$, which preserves
the nonzero sign. This contradicts odd $m$. The proof uses only
finite modular arithmetic and integer counting. It supplements,
rather than replaces, the general norm theorem.

\section{Triangle leaves: lifting a triplane without assuming cyclicity}
\label{sec:triangular}
If every leave cycle is a triangle, contracting the triangles gives a
symmetric design in which two points lie on three common blocks, a
\emph{triplane}. This quotient construction is related to Biggs and Ito's
small-excess design covers \cite{biggsito}. We ask when this step can be reversed. Triangular leaves are
the remaining candidate shape at order 135 in the separate computer-assisted
supplement, and the lifting question is of independent interest. Schroeder's
thesis \cite{schroeder}, Proposition 4.1.6 and Conjecture 4.1.7,
addresses when three-fold covers of symmetric \(\lambda=3\) designs
admit cube-root weightings; he notes a gap in an earlier argument
of Biggs and Ito for arbitrary parameters. We give an exact
criterion that does not assume the conjecture.

\begin{theorem}[Sign class and ternary code]\label{thm:triangle}
A uniform-triangle leave configuration of order \(3m\) and degree \(k\)
has a quotient \(W\) which is a symmetric \(2\)-\((m,k,3)\) design.
Conversely, fix such a binary design incidence \(W\). On its support
edges choose signs \(\epsilon_{ij}\) and phases \(t_{ij}\in\mathbb F_3\),
using the permutation \(x\mapsto\epsilon_{ij}x+t_{ij}\) in each block.
The resulting physical lift is valid exactly when the following
conditions hold:
\begin{enumerate}
\item every supported square has sign product \(+1\);
\item for each pair of row indices \(i,h\), their three common
columns \(j_1,j_2,j_3\) give offsets
\(d_j=\epsilon_{hj}(t_{ij}-t_{hj})\) satisfying
\(d_{j_1}+d_{j_2}+d_{j_3}=0\) and \(d_{j_1}-d_{j_2}\ne0\).
\end{enumerate}
Modulo local reflections, the admissible sign classes form
the first binary cohomology of the support square complex,
of dimension \(|E|-\operatorname{rank}_{\mathbb F_2} S-(2m-1)\),
where \(S\) is its square-equation matrix and \(E\) its edge set.
For a fixed class, the sum equations define a ternary linear space
\(V\), and the difference forms define a map \(D:V\to\mathbb F_3^{\binom m2}\).
A valid lift exists if and only if \(D(V)\) contains a full-weight word.
\end{theorem}
\begin{proof}
Every nonzero \(3\times3\) block is a permutation, since distinct
rows in a triangle are disjoint and the block has constant margins.
The quotient has row and column sums \(k\) and each distinct row
pair has three common columns (nine cross pairs, three per common
column cycle). Conversely over \(\mathbb F_3\), each permutation is
uniquely affine; for a fixed pair of fibers the shared columns yield
relations \(y=\epsilon_{hj}\epsilon_{ij}x+d_j\).
The three graphs must partition all nine pairs. Affine graphs of
different slopes intersect exactly once; with common slope, they are
disjoint iff their offsets are distinct. Three ternary offsets are
distinct exactly when their sum is zero and their first two differ.
This proves the row condition, and column disjointness and exact
leave follow by the regular degree count. Thus this is a criterion
for the literal binary lift, not a relaxation.

A sign is a binary one-cochain; local reflections are coboundaries.
Fixed squares are exactly cocycle equations. The support connected
graph has \(2m\) vertices, giving the displayed dimension. On a fixed
sign assignment, translations of local coordinates act by
\(t_{ij}\mapsto t_{ij}+h_j-\epsilon_{ij}h_i\).
Their space lies in \(V\) and is annihilated by \(D\); it has
dimension \(2m-1\) for balanced signs and \(2m\) otherwise,
by connected sign propagation over \(\mathbb F_3\).
Thus the full-weight criterion also holds on its gauge quotient.
For labeled phases, exact inclusion--exclusion gives
\[
 \#\{t\in V : D(t)\text{ full weight}\}
 =\sum_{U\subseteq\binom{[m]}2}(-1)^{|U|}
       3^{\dim V-\operatorname{rank}(D_U|_V)}.
\]
This enumeration need not be efficient. By Theorem~\ref{thm:kernel},
the cycle-fixing rotation group has order three exactly in the
balanced sign class, otherwise one. A nontrivial sign class alone
is not a counterexample to Schroeder's conjecture: it must admit
the nonzero phase differences as well.
\end{proof}

\paragraph{Sign stability.}
The first condition of Theorem~\ref{thm:triangle} makes sense
for any symmetric \(2\)-\((m,k,\lambda)\) design, \(k>\lambda\ge2\).
Choose a row switching minimizing the number \(E_-\) of negative
relative row-pair signs, and let \(d_i\) be the negative degree of row \(i\).
Then \(d_i\le(m-1)/2\) and
\begin{equation}\label{eq:sign-stability}
 \sum_i d_i^2\ge (m-1)c\sum_i d_i,\qquad
 c=\frac{(\lambda-2)k+2\lambda}{2(\lambda-1)k}.
\end{equation}
In particular \(E_-=0\) when \(k<2\lambda\). Otherwise if
\(E_->0\) then
\[
 E_-\ge\frac{(\lambda-1)k}{\lambda}(m-1)c(1-c).
\]
To prove this, fix row \(i\) and form the incidence \(B_i\)
between the other rows and columns containing \(i\).
Its column Gram is \((k-\lambda)I+(\lambda-1)J\).
The weighted triple graph \(B_iB_i^{\mathsf T}-\lambda I\)
has degree \(\lambda(k-2)\) and Laplacian gap \((\lambda-1)k\).
Its cut between the \(d_i\) negative neighbors and their complement
counts exactly the negative edges in the link with multiplicity,
because a triple sharing a column is balanced. The spectral cut bound
gives at least \((\lambda-1)k d_i(1-d_i/(m-1))\).
Summing over \(i\), each negative pair is counted \(\lambda(k-2)\)
times; rearranging gives \eqref{eq:sign-stability}. If any negative
edge remains, some \(d_i\ge c(m-1)\); its cut is at least
\((\lambda-1)k(m-1)c(1-c)\) and at most \(\lambda E_-\).
For \(\lambda=3\) this forces \((1/8-o(1))k(m-1)\)
negative relative edges, but does not prove universal cyclicity.
The spectral and local-to-global methods are standard
(\cite{kkl,evraka}); the constants here use the exact design link.

\section{Beyond deficiency two: rational and positive feasibility}
\label{sec:positive}
This independent extension is not needed for the four exclusions.
The preceding structural arguments use the zeros of the binary incidence
matrix, not only its rational Gram identities. At arbitrary deficiency,
the difference matters. We first characterize when
a rational solution of the Gram identities exists. We then prove an
obstruction that applies to every nonnegative solution but that rational
solutions can avoid.

Let \(R,C\) be rational symmetric \(n\times n\) matrices of common
row sum \(d\), with eigenvalues in \([-d,d]\), and let \(x>d\)
and \(k>0\) be rational with \(k^2=x+n-d\).
Write \(G_R=xI+J-R,\ G_C=xI+J-C\).
On the rational space \(\mathbf1^\perp\), for each irreducible factor
\(f\) of the leave characteristic polynomial let
\(F=\mathbb Q[T]/(f)\), \(\theta=T\bmod f\).
On the sector \(V_R=\ker f(R)\) define its intrinsic symmetric
\(F\)-bilinear form \(B_R\) by
\(\operatorname{Tr}_{F/\mathbb Q}(aB_R(v,w))=\langle av,w\rangle\)
for all \(a\in F\), with the analogous \(B_C\).
The trace pairing is nondegenerate; self-adjointness gives the
claimed symmetry and bilinearity, and both forms are totally positive
(the real eigenvalue decomposition gives their real embeddings).

\begin{theorem}[Relative trace-form criterion]\label{thm:rational}
There exists a rational matrix \(A\) with
\(AA^{\mathsf T}=G_R,\ A^{\mathsf T}A=G_C,\ A\mathbf1=A^{\mathsf T}\mathbf1=k\mathbf1\)
if and only if \(R,C\) are cospectral and in every centered sector
\((V_C,B_C)\cong (V_R,(x-\theta)B_R)\).
In a sector of dimension \(m\) over \(F\), write
\(\alpha=x-\theta\) and \(D_R,D_C\) for determinant squareclasses.
The sector criterion is equivalent to
\[
 \frac{D_C}{D_R\alpha^m}\in F^{\times2},\qquad
 c_w(B_C)=c_w(B_R)(\alpha,\alpha)_w^{m(m-1)/2}
                   (\alpha,D_R)_w^{m-1}
\]
at every finite place \(w\), with the usual Hilbert symbols and
Hasse invariants. Real signatures are already equal.
\end{theorem}
\begin{proof}
The positive Grams give invertibility, and equal margins and
associativity yield \(RA=AC\).
The centered subspaces split into rational orthogonal primary
sectors. The map \(A^{\mathsf T}\) from the \(R\)-sector to the
\(C\)-sector is \(F\)-linear, and its ordinary dot product is
\(\langle v,(x-R)w\rangle\).
Testing field multiples and using the trace pairing proves precisely
the claimed isometry. Conversely such maps on all sectors, together
with multiplication by \(k\) on constants, give a rational \(A^{\mathsf T}\)
with both Grams: one product follows from the isometry, the other
by its invertibility and the intertwiner. The final criterion is
Hasse--Minkowski classification, using the Hilbert-symbol expansion
of the Hasse invariant after multiplying a diagonal form by
\(\alpha\) \cite{serre,cassels}. This is a rational, not binary,
realization criterion.
\end{proof}

We now take actual simple \(d\)-regular leave graphs on
\(n=k(k-1)+1+d\) vertices, with \(k>0,d\ge1\) integral,
and suppose the same two Gram equations (with \(x=k-1\)) and
margins hold for a \emph{nonnegative real} matrix \(A\).
There is no invertibility assumption in the next theorem.

\begin{theorem}[Complement-partition rigidity]\label{thm:positive}
If some largest connected leave component, among the two shores,
has disconnected internal complement, then every leave component on
both shores has the same order \(a\) and the same multiset of
internal complement-component sizes. If there are at least two
leave components, those complement-component sizes are all equal.
In particular this latter condition holds whenever \(k-1>d\).
The conclusion also holds if only the one-shore premise is known
that all its leave components are copies of one connected regular
graph with disconnected complement.
\end{theorem}
\begin{proof}
Again \(RA=AC\), and the two Grams have the same spectra, even
without invertibility. On constants the Gram eigenvalue is \(k^2\);
removing one copy and subtracting from \(k-1\) shows the leaves are
cospectral, including their component counts.
For a nonzero block \(B\) between connected leave components \(H,K\)
of orders \(a,b\), the identity \(HB=BK\) forces constant positive
block margins \(u,w\) with \(au=bw\): the top eigenspace of each
connected regular graph is its constant line.
Writing \(S_H=J_a-I_a-H\), \(S_K=J_b-I_b-K\), we have
\[
 S_HB-BS_K=(w-u)J_{a,b}.
\]
If \(S_H\) is disconnected, each column of \(B\) has all its
positive entries within a single component of \(S_H\):
two rows in distinct components are adjacent in \(H\), so their
Gram entry is zero. Choose a row outside the column's support
component. At that entry \(S_HB=0\), whereas \(BS_K\ge0\).
Thus \(w\le u\) and \(a\le b\). The argument uses positivity,
not integrality. If \(a=b\), complement intertwinement is exact.
The support-component assignment of columns is constant on
every connected component of $S_K$. Indeed, if $y,y'$ were adjacent
in $S_K$ but assigned to distinct components of $S_H$, choose
$x$ with $B_{xy'}>0$. Then $(S_HB)_{xy}=0$ while
$(BS_K)_{xy}\ge B_{xy'}>0$, a contradiction.
Because every row has positive margin, the assignment is onto
the components of $S_H$; in particular $S_K$ is disconnected.
By the dual argument the analogous row assignment is constant
on each component of $S_H$. Thus the nonzero complement
subblocks match the components bijectively, and their common
positive margins $u=w$ force matched component orders to agree.
In particular a linked component of equal size has the same
disconnected complement partition.

Start at the hypothesized largest component. All linked components
have order at least as large and hence equal; propagate along the
graph of nonzero blocks, which is connected because rows in distinct
leave components have positive overlap one and all columns have
positive margin. This gives the first claim.
If two complement-component sizes differ, choose rows of these
different sizes in two distinct leave components, which must meet
in a column of a complement component of both sizes, contradiction.
If the internal complement is regular of degree \(c=a-1-d\)
and disconnected, each of its components has size at least
\(c+1=a-d\); therefore \(a\le2d\).
For \(k-1>d\), \(n>2d\), so there is more than one leave component.
Finally, under the one-shore premise all components of the other
shore have size at least \(a\); cospectrality gives the same count,
so their average is \(a\) and equality follows.
\end{proof}

If the common complement-component size is \(s\), \(a=hs\),
\(n=ma\), projection onto their constant indicators yields a
weighted matrix \(W\) with \(h\times h\) blocks zero or a scalar
\(u_{ij}\) times a permutation, and
\[
 WW^{\mathsf T}=W^{\mathsf T}W=(k+c)I+sJ-s\operatorname{diag}(J_h,\ldots,J_h).
\]
Here \(c=a-1-d\). The coarser leave-component quotient
\(U=(u_{ij})\) satisfies
\(UU^{\mathsf T}=U^{\mathsf T}U=(k-1-d)I+aJ\) and
\(\sum_j u_{ij}(u_{ij}-1)=c\), and both quotients have margins \(k\).
Indeed these are the original Grams restricted to invariant
indicator spaces, using the matched complements. For binary \(A\)
the weights are integers, so \(c\) is even and there are at most
\(c/2\) weights at least two in each quotient row.
The same identities with complete multipartite leaves are special cases.

\begin{corollary}[Infinite rational-positive separation]\label{cor:gap}
For infinitely many fixed odd deficiencies \(d\), infinitely many
degrees \(k\) have a prescribed leave graph with exact simultaneous
rational Gram realization, including both margins, but no
nonnegative real realization (even allowing any dual leave).
This does not rule out configurations with a different leave at
those parameters.
\end{corollary}
\begin{proof}
Let \(p,q\) be positive odd integers with \(a=p^2+q^2+4\ge14\),
and take \(S_0=C_l\sqcup C_{a-l}\) for odd \(3\le l<a/2\).
The complement \(H=J_a-I_a-S_0\) is connected
\(d\)-regular with \(d=a-3\), and has disconnected internal complement
of unequal sizes. Choose positive \(t\equiv1\pmod{4a}\),
\(k=t^2+a-2,\ n=k(k-1)+a-2,\ m=n/a\).
Then \(m\) is an integer divisible by four, \(k-1-d=t^2>0\).
Take \(R=C\) to consist of \(m\) copies of \(H\).
Theorem~\ref{thm:positive} excludes a nonnegative incidence
for this one-shore leave.

On each odd cycle of length \(j\) take the symmetric step
adjacency of step \((j+1)/2\); their direct sum \(T_0\) satisfies
\(T_0^2=2I+S_0,\ T_0\mathbf1=2\mathbf1\).
The following commuting-block quaternion matrix is integral:
\[
 D_0=\begin{pmatrix}
 tI&-pI&-qI&-T_0\\pI&tI&-T_0&qI\\
 qI&T_0&tI&-pI\\T_0&-qI&pI&tI
 \end{pmatrix}.
\]
Both Grams equal \(I_4\otimes(kI+S_0)\), by direct block
multiplication. Put \(Q_0=J_a/a,\ P_0=I-Q_0\),
let \(D_m\) be \(m/4\) copies of \(D_0\), and set
\[
 V_0=tI_m+(k-t)J_m/m,\qquad
 A=D_m(I_m\otimes P_0)+V_0\otimes Q_0 .
\]
The summands occupy complementary orthogonal spaces, and
\(V_0^2=t^2I_m+aJ_m\) since \(k^2-t^2=n=am\).
Both margins are \(k\). Thus
\[
 AA^{\mathsf T}=A^{\mathsf T}A
 =I_m\otimes(kI+S_0-J_a)+J_m\otimes J_a
 =(k-1)I+J-R .
\]
All entries are rational; the Gram is positive definite.
For example \(p=3,q=1,a=14,l=5,t=1,k=13,n=168\);
holding \(a=14\) and taking \(t=1+56z\) gives infinitely
many degrees at deficiency 11. Taking \(q=1\) and increasing
odd \(p\) supplies infinitely many fixed deficiencies.
\end{proof}
This construction separates rational from nonnegative feasibility,
including the full relative trace-form criterion, not merely
determinants or a selected norm test. Its signed real entries can
cancel overlaps that nonnegative entries cannot.
It is distinct from a new general nonexistence theorem at the
same order and from a sufficiency theorem for spectral conditions.

\section{Formalization and reproducibility}\label{sec:assurance}
Part of this paper has been checked in the Lean proof assistant. We describe
exactly which statements are covered and which are not.

\subsection{The protected comparison}
The general development uses Lean 4.36.0 and a pinned Mathlib revision. Its
input is the original binary square incidence matrix, with both margins
\(k\), pair intersections at most one and order \(k(k-1)+3\). It constructs
both leaves and their cycle layouts from this matrix, rather than assuming
them.

A separate \texttt{Challenge.lean}, depending only on Mathlib, states thirty
target theorems with their proofs left blank. The solution file proves them.
The Lean Comparator then checks in a sandbox that every statement in the
solution agrees with the challenge, that the proofs use only the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and that
the bundled proof kernels accept them. The command is
\begin{quote}\small\ttfamily lake comparator --config comparator.json
--paranoid\end{quote}
The earlier version~5 package failed the protected comparison because two
auxiliary definitions received different internal names in the challenge
and solution, despite unchanged mathematical content. The repair moved one
unchanged definition to another file and explicitly named one universe
variable; the challenge and comparator configuration were unchanged.

The immutable version~6 package was then frozen and independently replayed.
A normal strict source build checked all 48 project modules with trust
level zero and warnings treated as errors, and the statement signatures
agreed byte for byte. On the same frozen package the protected comparison
ran with the bubblewrap sandbox enabled and exited successfully on all
thirty targets; all six bundled proof kernels accepted the solution.
The thirty targets use only the three standard axioms listed above.
The SHA-256 digest of the frozen package's manifest is
\begin{quote}\small\ttfamily
d4726568ad51e012d2098af736d40fe0503c2717a7be1fab3d00698d1d996214
\end{quote}
The build and comparison receipts accompany the
\href{https://github.com/jjtripodo-lgtm/olympus-deficiency-two-lean/tree/82b8a0eb7bb1c09905bd3c555abc6be8c70e7166}{frozen version~6 source}.
The later modern module-header port (version~8) preserves the thirty
manuscript target statements and the mathematical proof text. Its 51 Lean
files recover the donor bytes after removal of the documented module-header
and exposure changes. The comparator configuration additionally requires
six auxiliary theorem proofs; these are proof obligations concerning shared
helpers, not six new manuscript results. Its independent ordinary strict
build checked all 51 files, and a local diagnostic accepted 36 targets;
the local protected attempt was blocked by the host sandbox. Subsequently,
the registry's protected mechanical verification succeeded in run 51879945239
on December 26, 2026, at 01:59 UTC. Editorial review remains queued;
this is not a registration or a human verification claim. The
\href{https://github.com/jjtripodo-lgtm/olympus-deficiency-two-lean/tree/7cf90893174606d5e84e221ff69402cfaa37d747}{immutable version~8 source}
includes the port-specific verification and statement map. The older
map uses version-1 manuscript numbering (the four exclusions were
Theorem~28 there); Table~\ref{tab:targets} below uses this revision's
numbering, with unchanged mathematical labels and
the same thirty manuscript targets, all in the namespace
\texttt{SymconfGeneral}.

{\small
\begin{longtable}{p{.36\linewidth}p{.56\linewidth}}
\caption{The thirty targets accepted by the protected Comparator (frozen version 6).}\label{tab:targets}\\
\toprule
Statement in this paper&Lean targets\\
\midrule
\endfirsthead
\toprule
Statement in this paper&Lean targets\\
\midrule
\endhead
\bottomrule
\endfoot
Block structure (Lemma~\ref{lem:block}), supporting facts&
\raggedright\ttfamily component\_degree\_rotate, outside\_component\_unique\tabularnewline
Common cycle profile (Section~\ref{sec:leave})&
\raggedright\ttfamily original\_match\_cycle\_components\tabularnewline
Divisor-minimal strata (Theorem~\ref{thm:stratum})&
\raggedright\ttfamily actual\_Cstar, actual\_minimal\_neighbour\_multiple,
points\_multiplicity, eligible\_cardinality, normalized\_budget,
actual\_normalized\_capacity\tabularnewline
Cross-stratum links (Theorem~\ref{thm:crossstratum})&
\raggedright\ttfamily actual\_cross\_lcm, actual\_cross\_capacity,
actual\_component\_cross\_card, actual\_component\_cross\_cycles\tabularnewline
Discriminant \(-11\) rule (Corollary~\ref{cor:11})&
\raggedright\ttfamily actual\_minimal\_length\_divisor,
actual\_minimal\_length\_divides\_norm, actual\_minimal\_divisor\_residue,
actual\_minimal\_not\_eleven\_sq, actual\_forbidden\_primePower,
actual\_eleven\_power\_requires\_eleven\tabularnewline
Divisor lattice (Theorem~\ref{thm:ideal})&
\raggedright\ttfamily actual\_core\_incidence, actual\_lengths\_lcm,
actual\_strict\_core\_nesting, actual\_core\_is\_principal,
actual\_lengths\_maximum\_eq\_lcm, pointsDividing\_gcd,
actual\_core\_join\tabularnewline
Parity (Theorem~\ref{thm:parity-lattice})&
\raggedright\ttfamily actual\_principal\_cumulative\_parity,
actual\_full\_parity\_inversion\tabularnewline
Four exclusions (Theorem~\ref{thm:fourcases})&
\raggedright\ttfamily FiniteTrace.actual\_trace\_norm\_even,
FiniteTrace.actual\_four\_case\_exclusion\tabularnewline
\end{longtable}}

The last target assumes only the original incidence, the relation between
order and degree, and \(k\in\{15,18,24,34\}\). In particular the norm
condition used there is proved, not assumed.

Three differences between the targets and the written statements should be
noted. Theorem~\ref{thm:ideal}'s target \texttt{actual\_core\_incidence}
constructs the selected incidence and establishes its size and degree bound
and the degree gap; it does not separately state that its leaves are
exactly the selected cycles. That identification now has a separate strict
replay described in Section~\ref{sec:additional-lean}. The Corollary~\ref{cor:11} residue target
\texttt{actual\_minimal\_divisor\_residue} concerns positive divisors of a
divisor-minimal length \(a\), whereas the written corollary also treats
divisors of \(an_a\). In particular, the protected divisibility exclusion
\(121\nmid a\) does not by itself assert \(121\nmid an_a\).
Both broader statements have now been checked separately as described
in Section~\ref{sec:additional-lean}. The logarithmic
form of the chain bound is a written consequence of the nesting inequality.
The finite norm target uses the ten explicit valid witnesses;
the general number-field norm theorem remains written only.
The unconditional four-exclusion endpoint requires no supplied norm witness
or assumed leave layout.

\subsection{Lean results outside the comparison}\label{sec:additional-lean}
The full-stratum extension of Corollary~\ref{cor:11} has a separate strict
Lean 4.36.0 kernel replay with trust level zero and warnings treated as
errors.

The four declarations in the namespace
\texttt{SymconfGeneral} are
\begin{quote}\small\ttfamily\raggedright
actual\_length\_count\_card\\
actual\_minimal\_stratum\_norm\\
actual\_minimal\_stratum\_divisor\_residue\\
actual\_minimal\_stratum\_not\_eleven\_sq
\end{quote}
respectively identifying the actual stratum cardinality \(an_a\), proving
its quadratic size identity, treating every positive divisor of \(an_a\),
and proving \(121\nmid an_a\). They use only the standard axioms.
They are separate private-revision results, not among either the thirty
manuscript targets or the six added helper proof obligations of the public
version~8 package.

The identification of both selected leaves in Theorem~\ref{thm:ideal}
has also been checked separately. The following declarations are in the
same namespace:
\begin{quote}\small\ttfamily\raggedright
actual\_core\_incidence\_both\_leaves\\
selected\_leave\_cycle\_blocks\\
actual\_core\_selected\_cycles
\end{quote}
They give the two restricted original leave matrices, the block diagonal
matrices of the selected cycle adjacencies in their original cycle-site
coordinates, and the selected core with these exact leaves. All three
passed strict Lean 4.36.0 kernel replay using only standard axioms,
outside the protected version~6 and version~8 targets.

For the cage application, two supplementary declarations have passed
strict kernel replay:
\begin{quote}\small\ttfamily\raggedright
no\_bipartite\_426\_egirth\\
lower\_fifteen\_six\_428\_from\_external
\end{quote}
The first excludes a bipartite 15-regular graph of order 426 with
extended girth at least six, by constructing the literal incidence and
using the four exclusions. The second derives the lower bound 428 with
explicit external hypotheses: the lower bound 426 and the small-excess
bipartition result, available as formal statements in the public
Leaps in Bounds project~\cite{leaps}. The adapter to the actual external
theorems is written but has not been kernel-composed with them:
the external dependency closure remains to be checked locally. Thus
the full unconditional cage bound 428 is not claimed as kernel-verified
here. Both written cage bounds remain outside the protected comparison.

Lemma~\ref{lem:parity}, the transition recurrence, the integer link counts and
the occupancy budgets of Theorem~\ref{thm:mobius}, and an exact integer form of
the chain bound have separate kernel-checked proofs. They are not among the
thirty targets.

The nonexistence theorems at orders 75 and 113 have their own Lean proofs:
\begin{center}\small
\begin{tabular}{ll}
\toprule
Theorem& Lean declaration\\
\midrule
\ref{thm:75}&\texttt{Symconf75.no\_unrestricted\_incidence75}\\
&\texttt{Symconf75.no\_symconf\_75\_9}\\
\ref{thm:113}&\texttt{Symconf113.no\_incidence113}\\
&\texttt{Symconf113.no\_symmetric\_configuration\_113\_11}\\
\bottomrule
\end{tabular}
\end{center}
The first declaration in each pair says that no integer matrix satisfies the
incidence conditions. The second gives the point--line version. These proofs
use Lean 4.31.0-rc1 and Mathlib revision
\begin{quote}\small\ttfamily 0ed37c9258f123a2c76a2175596f75c2bd50f941\end{quote}
Recorded clean builds completed 173 and 390 project modules respectively, and
the final theorems use only the three standard axioms. The proofs do not
assume a custom axiom, the classification of the 78 designs, or the external
ruler nonexistence theorem. They have not been put through the protected
comparison. A migration of the order-75 proof to the current toolchain has
checked 115 of 173 modules, but not yet the final theorem.

\subsection{What is not formalized}
The following have written proofs only: Theorems~\ref{thm:kernel},
\ref{thm:gauge}, \ref{thm:sector}, \ref{thm:norm}, \ref{thm:triangle},
\ref{thm:rational} and~\ref{thm:positive}, the corollaries derived from them,
and the parts of Theorem~\ref{thm:mobius} not mentioned above. The norm
condition is formalized only for the ten witnesses used in
Theorem~\ref{thm:fourcases}. For order 135 there is a conditional Lean chain
for the short cycles, which assumes stated attachment, projection and margin
hypotheses; it is not a classification. The earlier results at \(59_8\) and
\(93_{10}\) are credited in \cite{tripodo59,tripodo93} and are not new here.

\appendix
\section{Additional local tests for finite applications}\label{sec:local}
This appendix collects the elementary tests on a single leave cycle that are
used at orders 75 and 135.

Lemma~\ref{lem:block} and Section~\ref{sec:oriented} give the
periodicity, single-orientation masks and comparable lengths of nonzero
blocks. In unequal blocks the long-side margin is one. In particular,
a long cycle cannot link to two short cycles whose lengths have least
common multiple less than the long length: two distinct positions
separated by that least common multiple would repeat both incidences.

Fix a row cycle of length \(a\). Every shift \(d\ne0,\pm1\) yields
exactly one common column, and shifts \(\pm1\) yield none. Each shorter
block contributes at precisely the shifts that are nonzero multiples of
its shorter length; equal blocks contribute their support differences.
This gives a partition of the unoriented distances
\(\{2,\ldots,\lfloor a/2\rfloor\}\). A double occurrence is forbidden;
the antipodal distance \(a/2\) cannot arise from an equal block because
it comes in pairs. Longer links contribute no within-cycle intersections.
The degrees and exact row moments must also hold on both shores.

The common margins \(u_{ij},v_{ij}\) of a block of sizes \(a_i,a_j\)
satisfy \(a_i u_{ij}=a_j v_{ij}\), \(\sum_j u_{ij}=k\) and
\(\sum_i v_{ij}=k\). The original overlap identities give
\[
\sum_j a_j v_{ij}^2=a_i(a_i+k-3),\qquad
\sum_j a_j v_{ij}v_{hj}=a_i a_h\quad(i\ne h).
\]
If \(0<d<a_i\), the period constraints imply
\(\sum_{j:\gcd(a_i,a_j)\mid d} u_{ij}\le1\).
Those integer tests are necessary, not claims of existence. The
finite proofs below refine them using literal physical incidence constraints.

\section{Nonexistence at order 75}
Our earlier order-93 work \cite{tripodo93} excluded the Hamiltonian
profile at order 75; here we close the unrestricted order.
\begin{theorem}\label{thm:75}
There is no symmetric configuration \(75_9\); equivalently, there is no
\(A\in\{0,1\}^{75\times75}\) with every row and column sum 9 and
\(\sum_j A_{ij}A_{i'j}\le1\) for \(i\ne i'\).
\end{theorem}

The formal development starts with an arbitrary matrix satisfying the
literal incidence predicate, constructs both leave graphs and physical
ordered cycle coordinates, and proves the common-profile and block facts.
The verified finite coverage and profile exclusions reduce it to fifteen
profiles. Here exponent notation denotes multiplicity of a cycle length.
The single 75-cycle falls to a direct residue-based cyclic exclusion
(\texttt{CyclicRuler75}); the remaining fourteen are exactly the rows of
Table~\ref{tab:cases}. No global cyclic assumption is used.
\begin{table}[ht]
\centering\small
\caption{The final fourteen-profile reduction and formal consumers.
The module name identifies the exact proof route, not an external oracle.}
\label{tab:cases}
\begin{tabular}{ll}
\toprule
Profile(s)&Kernel-checked exclusion module\\
\midrule
\(5+35^2\)&\texttt{Odd35Final}\\
\(5^3+15^4,\ 3+12^6,\ 3+6^2+12^5,\ 5^3+10^6\)&\texttt{VecCliqueChecks75}\\
\(3+9^8\)&\texttt{Nine75}\\
\(3^4+9^7,\ 3+6^{12},\ 3^5+6^{10},\ 3^9+6^8\)&\texttt{MixedBridge75}\\
\(3^3+6^{11},\ 3^7+6^9\)&\texttt{EvenParity75}\\
\(5^{15}\)&\texttt{Five75Final}\\
\(3^{25}\)&\texttt{Three75Final}\\
\bottomrule
\end{tabular}
\end{table}

The exact Lean coverage starts with 33 profiles allowed by the
weak-period conditions; 18 are excluded by finite two- or three-row tests,
leaving the fifteen just described. In the proof code
\texttt{incidence75\_remaining\_profiles} proves this disjunction, not merely a
list-membership statement for a solver's output.
The final consumer \texttt{Final75} handles all fourteen cases after the
Hamiltonian exclusion. We give examples of the mechanisms.

\paragraph{Profile \(5+35^2\).}
The margins force the two odd square 35-blocks on the relevant row to have
support sizes five and three. A binary odd-square wave solution is
circulant or reverse-circulant, by the additive decomposition in the sum
and difference coordinates. After independent translations, their nonzero
differences must avoid \(\pm1\) and multiples of five, be unrepeated, and be
disjoint across the two supports. The five-set has exactly one mark in each
residue class modulo five. Typing the five marks in that order, with the
first mark zero, reduces the search to seven choices at each subsequent
step; the translated three-set starts at zero. The condition
\texttt{no\_difference\_pair} is kernel-proved by an exact finite search
with soundness bridges from original incidences.

\paragraph{Profile \(3+9^8\).}
Rather than enumerate full weight matrices, the current proof uses the
short row cycle. Its induced cover on three columns over \(\Z/9\Z\) has
one mark in each residue class modulo three in every one of eight rows.
The sum of squared ordered differences for any such three-mark row is
\(3\bmod 9\). Summing over the eight rows gives \(24\bmod9\). Summing
instead over the nine ordered column-pairs, the required cover multiplicities
give \(6\) for distinct columns and \(4\) for the three same-column cases,
giving \(48\bmod9\). These residues differ. The local row identity and both
summations are explicit in \texttt{Nine75}; its original-incidence bridge
ensures the cover cannot be evaded by choosing different block orientations.

\paragraph{Profiles \(5^{15}\) and \(3^{25}\).}
For \(5^{15}\), the row margins have sum nine and sum of squares eleven,
hence exactly one double block, seven singleton blocks, and the rest zero;
the original block coordinates give a local cyclic cover around a chosen
leave cycle. The code constructs that local system in \texttt{Five75Bridge}
and excludes it by a kernel-checked cover search split into 29 shards.
For \(3^{25}\), every nonzero block is a permutation matrix. The quotient
would be a symmetric \(2\text{-}(25,9,3)\) design. An older proof invoked
Denniston's enumeration \cite{denniston}; the present route does not.
In \texttt{Three75Bridge}, a reference row cycle is chosen and its nine
neighboring column triples normalized by the actual incidence. The remaining
row cycles induce a literal finite local cover on those triples together
with the untouched columns. The pair-overlap constraints of this system are
proved from the absence of rectangles and exact intersections across
different cycles. Sixteen pieces of a local-cover exclusion certificate
are checked in \texttt{Three75Final}, including the implications linking
earlier excluded pieces to later branches. This excludes an arbitrary
quotient without enumerating its isomorphism classes.

The remaining cases use moment, compatibility, periodicity and determinant
parity conditions, checked by the modules in Table~\ref{tab:cases}.
A finite search or a generated certificate is not taken as an axiom:
the formal proof checks its local conditions and completeness, and proves
that a literal counterexample would satisfy them.
The formal top-level proof is the disjunction elimination over precisely
these fourteen cases. This completes Theorem~\ref{thm:75}.

\subsection{Consequences for Ramsey numbers and codes}
Let \(b(n)\) denote the smallest positive integer \(b\) such that every
red/blue coloring of \(K_{b,b}\) contains a red \(C_4\) or a blue \(K_{1,n}\),
with the star center on either shore, as in \cite{hatala}.
\begin{corollary}\label{cor:ramsey}
\(b(67)=75\).
\end{corollary}
\begin{proof}
If a coloring of \(K_{75,75}\) has neither subgraph, every red degree is
at least nine. For a red vertex with degree \(d\), the sets of its neighbors'
other red neighbors are pairwise disjoint (otherwise a red 4-cycle occurs);
each has size at least eight and all lie on the remaining 74 vertices of
the original shore. Thus \(8d\le74\), so all red degrees are exactly nine,
contrary to Theorem~\ref{thm:75}.

For the matching lower bound, label both shores of \(K_{74,74}\) by
\(\Z/74\Z\), color \((i,j)\) red exactly when \(j-i\) belongs to
\[
 \{0,1,4,9,15,22,32,34\}.
\]
The 28 positive integer differences are distinct and at most 34, so their
positive and negative residues give 56 distinct nonzero differences
modulo 74. This excludes every red rectangle. Red degree is eight and
blue degree is 66, so there is no blue star with 67 leaves.
\end{proof}
\begin{corollary}
For the binary constant-weight code number \(A(n,d,w)\),
\[73\le A(75,16,9)\le74.\]
\end{corollary}
\begin{proof}
Distance at least 16 between weight-nine words is equivalent to overlap
at most one. At a fixed coordinate at most nine words can contain it, since
the eight other coordinates of these words are disjoint. Counting ones gives
at most 75 words; equality forces all column sums to be nine and is
excluded by Theorem~\ref{thm:75}. A projective plane of order eight gives 73
weight-nine words of distance 16; pad with two zeros.
\end{proof}
These two corollaries are written deductions, not claimed as named endpoints
of the Lean packages. The lower coloring's 56 differences, both
degree sequences and all 2,701 distinct-row overlaps were independently
recomputed exactly. We do not determine whether the code bound is attained
at 74, nor claim a bound for arbitrary irregular matrices.

\section{Order 113}
\begin{theorem}\label{thm:113}
There is no symmetric configuration \(113_{11}\), with no automorphism
assumption.
\end{theorem}
The nonexistence conclusion is already a written corollary of our
earlier work \cite{tripodo93} and Buratti--Stinson \cite{buratti}; the
contribution here is a direct, hypothesis-free Lean proof. The direct
original-matrix and leave-profile proof does not import the known ruler exclusion.
It treats two residual cases:
the Hamiltonian cycle and \(3+5+15^7\). In the latter case the formal
proof normalizes the types of seven long row and column cycles,
uses the kernel-checked census of their degree possibilities, and
derives a contradiction from two incompatible distance patterns modulo 15.
The Hamiltonian case yields a modular Golomb ruler in \(\Z/113\Z\)
of cardinality 11. Such a ruler has 110 distinct ordered nonzero
differences out of 112; the two missing differences are opposite. Since 113
is prime, multiply by a nonzero scalar and translate to arrange those
missing differences as \(\pm1\) and the first power sum as zero.
For \(0<2j<112\), summing \((x-y)^{2j}\) over pairs shows, with
\(p_i=\sum_{x\in D}x^i\) in \(\F_{113}\),
\[
 2+\sum_{i=0}^{2j}(-1)^i \binom{2j}{i}p_i p_{2j-i}=0.
\]
The signed elementary symmetric values of the eleven marks obey
Newton identities and vanish above degree eleven. The formal
\texttt{NoRulerMoments113} uses a kernel-checked polynomial certificate
to rule out their joint necessary conditions. This explicitly removes
the earlier external ruler hypothesis, and the original point-line
definition is connected by a proved equivalence to the literal matrix
predicate.

\section{Exact particular-base and catalogue applications}
For the Mathon quotient represented in Ge--Greig--Seberry
\cite{gegreig}, Example 6.22, one can explicitly construct \(W\)
as a \(5\times5\) block circulant with first row \(U,0,V,W_0,X\).
For \(3\times3\) matrices \(I,J\), let \(a\) be the forward cyclic
permutation, \(b=a^2\), and \(c\) the transposition of the last two labels.
Use
\[
 U=\operatorname{diag}(J,J,J),\quad
 V=(c)_{3\times3},\quad
 W_0=\begin{pmatrix}I&a&b\\a&b&I\\b&I&a\end{pmatrix},\quad
 X=\begin{pmatrix}b&a&I\\a&I&b\\I&b&a\end{pmatrix}.
\]
Its 540 support edges and a spanning tree of 89 edges give 451
tree-normalized coordinates. Exact binary square equations have rank
451. Ternary phase-sum rank is 439, hence free dimension 12, with
101 distinct projective pair-difference forms. Enumeration of
\(3^{12}\) coordinates yields exactly four translation gauges;
all four literal lifts pass binary incidence and leave checks.
Global inner reflection pairs them; the explicit base permutation
\[
 (i,r)_{\rm row}\mapsto(2i,P_r),\qquad
 (j,s)_{\rm col}\mapsto(2j-1,Q_s)
\]
with outer coordinates modulo five,
\(P=(6,5,1,4,0,8,2,7,3)\) and
\(Q=(7,5,0,2,6,4,3,1,8)\), interchanges the two pairs
after translation normalization. Thus all four form one
isomorphism class over this \emph{specified} quotient. This is
not a classification of all \(135_{12}\) configurations or a
new existence claim.

Two further exact checks demonstrate how the criterion operates
without phase enumeration. We record them with their evidence scope.
For the published complete catalogues of symmetric \(2\)-\((25,9,3)\)
and \(2\)-\((31,10,3)\) designs \cite{catalogues,denniston,spence},
all 78 and 151 bases respectively have zero sign cohomology.
The ternary phase-sum row span contains a pair-difference form
for every base, excluding every lift. All 465 forms vanish on
the kernel for every \(31\)-point base. These are exact checks
conditional on the classical catalogue completeness, not replacement
proofs of unrestricted orders 75 and 93.

The polar \(GQ(4,2)\) quotient, another \(2\)-\((45,12,3)\) design
\cite{coolsaet}, is obtained by taking the 45 lines of the minus-type
quadric \(x_0x_1+x_2x_3+x_4+x_4x_5+x_5=0\) over \(\mathbb F_2\),
joining distinct intersecting lines. It has binary sign rank 451.
On the tree-normalized ternary phase-sum kernel the ten pair forms
within each of the 27 five-point cliques span dimension one.
The 27 chosen representatives have rank six; enumerating \(3^6\)
image vectors leaves two everywhere-nonzero patterns, interchanged
by negation. Fixing one pattern leaves 720 projectively distinct
nonconstant affine forms, required all nonzero.
Whenever \(a,b,a+\sigma b\) occur (nonzero \(\sigma=\pm1\)),
the three constraints imply \(a=\sigma b\) in \(\mathbb F_3\).
Exact elimination of 720 such relations has rank 40 and leaves
six free coordinates. Among the remaining forms, in the deterministic
certificate coordinates with final constant coordinate zero, are
\[
 (0,1,1,2,2,2,0),\quad (1,2,1,0,1,2,0),
\]
their sum, and their difference. They cannot all be nonzero over
\(\mathbb F_3\). This exact finite certificate excludes the specified
polar base only. The ranks and gauge assignments are supplied
by the reproducibility crosswalk, not asserted to be Lean proofs.
The general three-fold cyclicity conjecture remains unresolved here.

\section*{Separate supplementary note on order 135}
The scoped computer-assisted analysis of order 135 is retained in a separate
supplement, with its own numbering and incomplete archival-assurance status.
It is not needed for the four unconditional exclusions in Section~\ref{sec:fourcases}.
\section*{Contribution and transparency}
The work was directed by John Tripodo. AI systems performed substantial
mathematical derivation, code generation, formalization, manuscript drafting
and automated independent checking. This is not a claim of human peer
review, nor of personal human verification of the formal development.
This contribution is primarily AI-generated; none has been personally
checked and understood by a human. The manuscript is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The
standalone Lean proof package (Apache-2.0), including the precise
statement-to-proof map and reproducibility controls, is available at
\href{https://github.com/jjtripodo-lgtm/olympus-deficiency-two-lean/tree/7cf90893174606d5e84e221ff69402cfaa37d747}{the version~8 proof repository};
the historical protected version~6 source remains
\href{https://github.com/jjtripodo-lgtm/olympus-deficiency-two-lean/tree/82b8a0eb7bb1c09905bd3c555abc6be8c70e7166}{pinned separately}.

\end{document}